\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=27mm,top=25mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{xcolor,titlesec,fancyhdr}
\definecolor{ink}{HTML}{143A63}
\definecolor{blue}{HTML}{174E82}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
 pdfauthor={Zikang Dong},pdftitle={A positive proportion of zeta gaps below 0.541875 of the mean}]{hyperref}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.55em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .8ex minus .2ex}{1.1ex}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\ord}{\mathcal U}
\newcommand{\Torus}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\cA}{\mathcal A}

\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\av}{\mathcal M_T}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\meas}{\operatorname{meas}}
\newcommand{\e}{\mathrm e}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} A positive proportion of zeta gaps\\[3pt]
below \(0.541875\) of the mean\par}
\vspace{8pt}
{\large\bfseries Zikang Dong\par}
\vspace{3pt}
{\small School of Mathematical Sciences, Soochow University, Suzhou, China\par
\href{mailto:zikangdong@gmail.com}{\texttt{zikangdong@gmail.com}}\par}
\vspace{3pt}
{\small 29 December 2026\par}
\end{center}
\begin{abstract}
We prove unconditionally that a positive proportion of consecutive
gaps between ordinates of zeros of the Riemann zeta function are
smaller than \(0.541875\) times the mean, counting multiplicities.
We weight integers by \(1+\log n/\log T\) and group the excluded
integers by the first prime factor that fails a size condition.
This allows us to integrate the remaining factors with their signs.
Under the Riemann hypothesis, for fixed
\(0<\theta\le1\) and \(\lambda>1/(1+\theta)\), a positive proportion
of gaps in every sufficiently high interval \([T,T+T^\theta]\)
are smaller than \(\lambda\) times the mean. For \(0.7\le\theta\le1\)
we obtain \(\lambda=1.08375/(1+\theta)\) unconditionally on intervals
of length \(Y^\theta\) starting in \([Y,2Y]\), outside a set of
arbitrarily small prescribed relative measure.
For resonators of length \(T^X\), fix \(0<X<1\) and a window
width \(0<\phi<1\). Some choice of lower cutoff, weight and
admissible polynomial makes the imaginary part of the limiting
diagonal negative if and only if \(\phi>1/(1+X)\).
At distance \(\delta\) above this threshold the least degree is
of order \(\log(1/\delta)\) for fixed \(X\).
\end{abstract}

\section{Main results}\label{secmain}
Write \(0<\gamma_1\le\gamma_2\le\cdots\) for the positive ordinates of the
nontrivial zeros of \(\zeta(s)\), repeated according to multiplicity, and put
\[
 N(T)=\#\{n:\gamma_n\le T\},\qquad
 D(\lambda)=\liminf_{T\to\infty}\frac{1}{N(T)}
 \#\left\{n:\gamma_n\le T,\ 
 \gamma_{n+1}-\gamma_n\le \frac{2\pi\lambda}{\log T}\right\}.
\]
\begin{theorem}\label{main}
For every fixed \(c>1\), as \(T\to\infty\),
\[
 \#\left\{n:T\le\gamma_n\le\gamma_{n+1}\le cT,\quad
  \gamma_{n+1}-\gamma_n<0.541875\,\frac{2\pi}{\log T}\right\}
 \gg_c T\log T .
\]
In particular \(D(0.541875)>0\). The weaker bound \(D(9/16)>0\) admits a proof by hand.
\end{theorem}

A zero off the critical line and its reflection have the same
ordinate. We include the resulting gaps of length zero. Lamzouri~\cite{L}
proved an unconditional positive-proportion result with the bound
\(0.7892\cdot 2\pi/\log\gamma_n\). For each \(\eps>0\), Durkan
and Pearce-Crump~\cite{DP} obtained infinitely many gaps below
\(1/2+\eps\) times the mean unconditionally, and a positive
proportion under the Riemann hypothesis (RH).

\begin{theorem}\label{short}
Assume RH. Fix \(0<\theta\le1\) and \(\lambda>1/(1+\theta)\).
Put \(H=T^\theta\). For all sufficiently large \(T\),
\[
 \#\left\{n:T\le\gamma_n\le\gamma_{n+1}\le T+H,\quad
    \frac{(\gamma_{n+1}-\gamma_n)\log\gamma_n}{2\pi}<\lambda\right\}
       \gg_{\theta,\lambda} H\log T .
\]
\end{theorem}
The Riemann--von Mangoldt formula gives \(N(T+H)-N(T)\sim H\log T/(2\pi)\).
At \(\theta=1\) this recovers the positive-proportion result of~\cite{DP}.
We may take \(\lambda=0.541875\) for every fixed \(\theta>733/867\).
The constant may deteriorate as \(\lambda\) approaches the threshold.

\newpage
\subsection*{The polynomial test}
Our argument draws on the work of Lamzouri~\cite{L} and of
Durkan and Pearce-Crump~\cite{DP}.
A one-sided Fourier projection produces a function \(W\) whose
imaginary part counts zeros in a short window. If small gaps were
sparse, this count would be zero or one off a set of measure \(o(T)\).
A polynomial whose imaginary part is nonnegative on the two
corresponding lines then gives a sign condition on a weighted mean.

Without RH we partition the frequencies before multiplying.
Proposition~\ref{mom} bounds the second moment of each relevant
product, and \eqref{rules} gives extra integrability on the conjugate
side. We round the logarithmic sizes of the prime factors upwards
and use the weight \(1+\log n/\log T\). At the first failed test
the remaining factors are automatically smaller than the last one
tested. Integrating them leaves four quantities to sum on a grid.

Under RH all ordered prime factors of total logarithmic size below
\(X<\theta\) are available. For a window of width \(\phi\) times the mean
the constant weight gives the limiting integral
\[
 \int_0^X\sin\bigl(\pi\phi(1+2x)\bigr)\dd x
 =\frac{\sin(\pi\phi X)\sin(\pi\phi(1+X))}{\pi\phi}.
\]
For \(0<\phi<1\) its sign is negative exactly when \(\phi>1/(1+X)\).
Theorem~\ref{threshold} gives the same threshold for the diagonal
\eqref{E} even when the weight, cutoff and polynomial vary.
When \(\phi=1/(1+X)+\delta\), the least degree of a negative test
tends to infinity as \(\delta\downarrow0\). By prescribing the same
squared Meixner--Pollaczek polynomial on both boundary lines,
Proposition~\ref{prop:degree} gives the bounds
\[
 \log(1/\delta)\ll_X m_X(\delta)\le
 \frac{\log(1/\delta)+\tfrac12\log\log(1/\delta)}{\log(1+\sqrt2)}+O_X(1).
\]
Theorem~\ref{extensions} treats a local strip condition and gives
unconditional estimates for most starting points.

\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Interval length under RH & Sufficient condition & Example of \(\lambda\)\\
\midrule
\(T\) & \(\lambda>1/2\) & \(0.5001\)\\
\(T^{0.99}\) & \(\lambda>100/199\) & \(0.503\)\\
\(T^{0.9}\) & \(\lambda>10/19\) & \(0.527\)\\
\(T^{0.85}\) & \(\lambda>20/37\) & \(0.541875\)\\
\(T^{1/2}\) & \(\lambda>2/3\) & \(0.667\)\\
\bottomrule
\end{tabular}
\end{center}
\begingroup\small
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section{\vskip 0.65pt\@dottedtocline{1}{0em}{2em}}
\makeatother
\tableofcontents
\endgroup
\newpage

\section{A one-sided zero count}\label{one}
Fix \(1/2<\phi<1\), let \(L=\log T\), \(a=\pi\phi\), \(v(n)=\log n/L\),
and take \(c>1\) fixed. Suppose along a sequence tending to infinity that
the number of consecutive pairs internal to \(I=[T,cT]\) with gap
strictly less than \(2a/L\) is \(o(TL)\). In Sections~\ref{one}--\ref{cert} all asymptotics in \(T\)
are taken along this sequence unless otherwise specified. Put
\[
 F(t)=\sum_{\rho=\beta+i\gamma}\one_{\{|t-\gamma|<a/L\}},
\]
where both positive and negative ordinates are included.
Choose \(w\ge 0\) smooth of integral one and compactly supported in
\((1,c)\). Fix a compact interval \(J\subset(1,c)\) containing \(\supp w\)
in its interior. Choose a real \(\chi\in C_c^\infty((1,c))\) equal to
one near \(J\). Write \(\chi_T(t)=\chi(t/T)\) and set
\[
 \av U=\frac{1}{T}\int_\R w(t/T)U(t)\dd t,\qquad
 \|U\|_{p,J}=\left(\frac{1}{T}\int_{TJ}|U(t)|^p\dd t\right)^{1/p}.
\]
Write \(\dd\mu_T=\dd t/T\). The notation \(\|U\|_{p,\R}\) uses the
same normalization.

We use two unconditional estimates. The result of Fujii
\cite{F1,F2,F3} gives, for fixed positive integers \(k\),
\[
 \int_0^U (N(t+h)-N(t))^{2k}\dd t\ll_k U
 \quad\left(0\le h\le\frac{100}{\log U},\quad k\in\mathbb N\right).
\]
See also \cite[Theorem~2.2,
footnote~3, and Corollary~4.2]{MR} for the range of \(h\) and the
corresponding local bounds. Take \(U=(2c+2)T\) and \(h=2a/L\).
Translating the interval and taking \(2k\ge p\) gives
\(\int_I F^p\dd t\ll_{c,p}T\) for every fixed \(p\ge1\).

The zero-density bound announced by Conrey \cite{C} and proved by
Baluyot \cite[Theorem~1.2.1 and Section~3.6]{B} is, for every fixed
\(0<\theta<4/7\),
\begin{equation}\label{zd}
 N(\sigma,U)\ll_\theta U^{1-2\theta(\sigma-1/2)}\log U
 \qquad (1/2\le\sigma\le1),
\end{equation}
where only zeros with \(\beta>\sigma\), \(0<\gamma\le U\) are counted.
We use both the uniformity down to \(\sigma=1/2\) and the single
factor \(\log U\).

A block of \(m\ge2\) equal ordinates gives \(m-1\ge m/2\) zero gaps.
Reflection \(\rho\mapsto1-\bar\rho\) therefore gives \(o(TL)\)
off-line zeros in \(I\). For every fixed \(0<b<8/7\),
\begin{equation}\label{bad}
 \sum_{\gamma\in I,\ \beta\ne1/2}T^{b|\beta-1/2|}=o(TL).
\end{equation}
To see this, take \(b<b'<2\theta<8/7\), put
\(\Delta_\rho=|\beta-1/2|\), and let a star on a sum indicate the
restrictions in \eqref{bad}. By reflection and \eqref{zd},
\[
 \sum_\rho^* T^{b'\Delta_\rho}
 \ll TL\left(1+L\int_0^{1/2}T^{-(2\theta-b')v}\dd v\right)\ll TL .
\]
H\"older's inequality now gives
\[
 \sum_\rho^* T^{b\Delta_\rho}
 \le \left(\sum_\rho^* 1\right)^{1-b/b'}
      \left(\sum_\rho^* T^{b'\Delta_\rho}\right)^{b/b'}=o(TL).
\]

With \(\widehat g(\xi)=\int g(t)\e^{-2\pi i t\xi}\dd t\), let \(H\)
have multiplier \(-i\,\mathrm{sgn}(\xi)\), and set
\begin{equation}\label{defW}
 W=i\phi+(H+i)\{\chi_T(F-\phi)\}.
\end{equation}
The spectrum of \(W\) lies in \((-\infty,0]\). Since \(H\) preserves
real-valued functions and \(\chi_T=1\) on \(TJ\), we have
\(\im W=\phi+\chi_T(F-\phi)=F\) almost everywhere on \(TJ\).
By the \(L^p\) theorem for \(H\),
\begin{equation}\label{Wbounds}
 \|W-i\phi\|_{p,\R}\ll_{p,c,\chi}1\quad(1<p<\infty),\qquad
 \meas\{t\in TJ:F(t)\ge2\}=o(T).
\end{equation}
For the second assertion every such interval contains an internal
consecutive pair and each pair contributes at most \(2a/L\) in measure.

\begin{lemma}\label{cell}
Suppose that along a sequence \(T\to\infty\) only \(o(TL)\) consecutive
pairs with both ordinates in \([T,cT]\) have gap \(<2a/L\).
Let \(\psi\) be an even smooth function supported in \([-b,b]\),
\(0<b<1\), and let \(\Pi_\psi\) have multiplier \(\psi(2\pi\xi/L)\).
For \(1<p<\infty\) with \(pb<8/7\), we have along this sequence
\begin{equation}\label{cellid}
 \|\Pi_\psi W-Q_\psi\|_{p,J}=o(1),\qquad
 Q_\psi(t)=i\phi\psi(0)-\frac{2i}{\pi}
 \sum_{n\ge2}\frac{\Lambda(n)\sin(a v(n))}{\sqrt n\log n}
                 \psi(v(n))n^{-it}.
\end{equation}
\end{lemma}

\begin{proof}
We first take \(\psi\) real-valued. Put \(D_0=L/(2\pi)\) and define
the Schwartz function \(B\) by
\[
 \widehat B(u)=\psi(u)\frac{\sin(au)}{\pi u},\qquad
 \widehat B(0)=\phi\psi(0).
\]
Convolution gives \(\Pi_\psi F(t)=\sum_\rho B(D_0(\gamma-t))\).
The entire function \(h_t(z)=B(D_0(z-t))\) is real on the real axis
and decreases rapidly in every fixed horizontal strip. We apply
the unconditional Guinand--Weil formula in
\cite[Theorem~2.1]{MR} with
\(g(x)=(2\pi)^{-1}\widehat h_t(-x/(2\pi))\).
Indeed \(g\) is smooth and compactly supported, and Fourier inversion
gives \(\widehat g(z/(2\pi))=h_t(z)\) for all complex \(z\).
In the notation of \cite[Lemma~1, (11)]{GG} we thus have
\[
 h_t\!\left(\frac{\rho-1/2}{i}\right)
   = B\bigl(D_0(\gamma-t-i(\beta-1/2))\bigr),\qquad
 \widehat h_t(\xi)=D_0^{-1}\e^{-2\pi i t\xi}\widehat B(\xi/D_0).
\]
Substituting \(\xi=\pm\log n/(2\pi)\) gives, uniformly for
\(t\in\supp\chi_T\),
\begin{equation}\label{gw}
 \sum_\rho h_t\!\left(\frac{\rho-1/2}{i}\right)
 =\phi\psi(0)-\frac{1}{\pi}
 \sum_{n\ge2}\frac{\Lambda(n)\sin(a v(n))}{\sqrt n\log n}
 \psi(v(n))(n^{-it}+n^{it})+O_\psi(L^{-1}).
\end{equation}
Indeed the gamma term is
\(\widehat B(0)\log(t/(2\pi))/L+O_\psi(L^{-1})\) by Stirling's
formula. The pole terms are negligible by integration by parts, which
also gives for all \(A\ge2\)
\[
 |B(x+iy)|\ll_{\psi,A}\e^{2\pi b|y|}(1+|x|)^{-A}.
\]
Here one integrates the exponential in the complex variable \(x+iy\)
when \(|x|\ge1\). Zeros outside \(I\) have distance \(\gg T\) from
\(\supp\chi_T\), so their contribution to the difference is negligible
by \(N(v+1)-N(v)\ll\log(2+v)\) for \(v\ge0\) and symmetry.

To compare the two sums for interior zeros, use
\(K_\gamma(t)=(1+L|t-\gamma|)^{-4}\) and \(Z(t)=\sum_{\gamma\in I}K_\gamma(t)\).
On \(I\) we have \(\|Z\|_{q,I/T}\ll_q 1\) for all fixed finite \(q\ge1\).
Indeed, for \(m\le L(\gamma-t)<m+1\), the summand is
\(O((1+|m|)^{-4})\). When \(|m|\le TL/2\), Fujii's bound above applies
to the translated count with \(h=1/L\) on the enlarged positive
interval. Minkowski's inequality and summation over \(m\) give the
required bound for this part. For larger \(|m|\), the unit interval
bound gives a total \(O(L(TL)^{-3})\) pointwise, since \(\gamma\in I\).
Choose \(r>p\) with \(rb<8/7\). Pointwise H\"older gives
\[
 \sum_{\substack{\gamma\in I\\\beta\ne1/2}}
  T^{b|\beta-1/2|}K_\gamma
 \le \left(\sum_{\substack{\gamma\in I\\\beta\ne1/2}}
  T^{rb|\beta-1/2|}K_\gamma\right)^{1/r} Z^{1-1/r}.
\]
Here the sparse-gap hypothesis enters through \eqref{bad} with
exponent \(rb\). Since \(\int K_\gamma\ll L^{-1}\), the normalized
integral of the sum in parentheses is \(o(1)\). H\"older in \(t\)
with the moment \(q=p(r-1)/(r-p)\) of \(Z\) proves that the displayed
majorant is \(o(1)\) in normalized \(L^p(I)\).

It remains to localize the projected count. Put
\[
 E_T=\Pi_\psi(\chi_T(F-\phi))-\chi_T\bigl(\Pi_\psi F-\phi\psi(0)\bigr).
\]
The convolution defining \(E_T\) contains the difference
\(\chi_T(t-v)-\chi_T(t)\ll |v|/T\). For \(|t|\le 2cT\), the bound
\(F(t-v)\ll\log(2+|t|+|v|)\) and the kernel \(D_0\check\psi(D_0v)\)
give \(E_T(t)\ll T^{-1}\). Outside this range the distance to
\(\supp\chi_T\) gives rapid decay. Thus \(\|E_T\|_{p,\R}=o(1)\).

The multipliers \(\Pi_\psi\) and \(H\) commute on \(L^p\), so
\[
 \Pi_\psi W=i\phi\psi(0)+(H+i)\{\chi_T(\Pi_\psi F-\phi\psi(0))\}
                      +(H+i)E_T.
\]
The main constant in \eqref{gw} therefore cancels \emph{before} we
apply \(H+i\), leaving no term proportional to \(H\chi_T\).
The comparison of the two zero sums, after multiplication by \(\chi_T\),
has error \(o(1)\) in \(\|\cdot\|_{p,\R}\), as does the error in
\eqref{gw}. Both remain \(o(1)\) after applying \(H+i\) by its global
\(L^p\) bound.
For each wave \(\chi_T n^{\pm it}\), its Fourier transform is
\(T\widehat\chi(T(\xi\mp\log n/(2\pi)))\). Its \(L^1\) mass on the
opposite half-line is \(O_A((T\log n)^{-A})\). Thus \(H+i\)
keeps the negative wave with multiplier \(2i\) and annihilates the
positive wave up to a summably small error. Since \(\chi_T=1\) on
\(TJ\), this proves \eqref{cellid}. For a complex-valued even \(\psi\)
apply the real-valued result separately to \(\Re\psi\) and \(\Im\psi\)
and use linearity.
\end{proof}

\section{Prime factors and integrability}\label{res}
Fix \(0<\eta<X<1\) and write \(d=4/7\).
Use ordered vectors \(\mathbf u=(u_1,\ldots,u_k)\) with
\(u_1>\cdots>u_k>\eta\), \(S_j=u_1+\cdots+u_j\), \(S_0=0\),
and \(x=S_k<X\). We call the vector admissible if at each step
\(1\le j\le k\) it satisfies the condition
\begin{equation}\label{rules}
 S_j+u_j<1\quad\text{or}\quad
 (j=1,\ u_1<d)\quad\text{or}\quad
 (S_{j-1}<1/2,\ u_j<1/3).
\end{equation}
Include the empty vector, with \(x=0\). Denote this family by
\(\cA_{\eta,X}\). Every subvector of an admissible vector is admissible.
Deleting earlier entries only decreases the partial sums, and a retained
original first entry stays first.

For a squarefree \(n\), let \(\mathbf u(n)\) consist of
\(\log p/L\) for \(p\mid n\), in decreasing order.
Take a real weight \(b\) with \(b(\varnothing)=1\). On each nonempty
simplex let \(b\) be a finite sum of products \(\prod_i b_i(u_i)\)
with \(b_i\in C_c^\infty((\eta,1))\) supported in disjoint, strictly
ordered closed intervals. For each such box and each \(j\) require
one of the three tests in \eqref{rules} to hold throughout the box,
including its upper corner. We also require the sum of the upper
endpoints to be strictly less than \(X\).
Define
\begin{equation}\label{resdef}
 R(t)=\sum_{n\ {\rm squarefree}}
      \frac{\mu(n)b(\mathbf u(n))\e^{-ia v(n)}}{\sqrt n}\,n^{-it},
\end{equation}
where \(b\) is extended by zero. We will approximate the indicator of
\(\cA_{\eta,X}\) by such weights only after passing to the limit in \(T\).

\begin{lemma}\label{Rbound}
Under the sparse-gap assumption of Section~\ref{one}, for each fixed
weight as above there is \(\delta>0\) such that
\(\|R\|_{2+\delta,J}\ll 1\). The same conclusion holds for each box
separately and after any fixed finite smooth subdivision of its factors.
\end{lemma}
\begin{proof}
One box is, apart from sign, a product of sums
\[
 P_i(t)=\sum_p b_i(v(p))\e^{-ia v(p)}p^{-1/2-it},
\]
where \(p\) is prime. Write \(v_i\) for the upper endpoints.
For fixed nonnegative integers \(m_i\),
\begin{equation}\label{mvt}
 \sum_i m_i v_i<1
 \quad\Longrightarrow\quad
 \left\|\prod_i P_i^{m_i}\right\|_{2,J}\ll1 .
\end{equation}
Indeed, the polynomial has length \(N\le T^{1-\eps}\) for some
\(\eps>0\). The multiplicity of each factorization is at most
\((\sum_i m_i)!\), and \(\sum_{T^\eta<p\le T}1/p\ll_\eta1\).
The coefficients thus have bounded sum of squares. We use the
mean value theorem of Montgomery and Vaughan
\cite[Corollary~3, (1.11)]{MV}, in the form
\begin{equation}\label{MVbound}
 \left\|\sum_{n\le N}c_n n^{-it}\right\|_{2,J}^2
   \ll_J (1+N/T)\sum_{n\le N}|c_n|^2 .
\end{equation}
Translating the interval only changes the phases of the coefficients.

Each of the three rules at step one implies \(v_1<d\).
Choose \(p_0>2\) with \(p_0v_1<8/7\).
On the positive axis use the multiplier
\(\psi(u)=b_1(u)\e^{-iau}/\sin(au)\), extended evenly. This function
is smooth since the support of \(b_1\) is separated from \(0\) and
\(0<au<\pi\) there. By \eqref{Wbounds} and convolution,
\(\|\Pi_\psi W\|_{p_0,J}\ll1\). Lemma~\ref{cell} therefore gives
\(\|Q_\psi\|_{p_0,J}\ll1\). The prime terms in \(Q_\psi\) equal
\(-2iP_1/\pi\). Prime squares contribute
\(O(\sum_{T^{\eta/2}\le p\le T}1/p)\) in absolute value, and the
sum over higher powers converges absolutely. This proves
\(\|P_1\|_{p_0,J}\ll1\). The strict inequality \(v_1<4/7\) is
needed here.

Let \(Y=\prod_{i<j}P_i\) have a bounded \(2+\delta'\) moment.
If \(S_j+u_j<1\) at the upper endpoints, then \eqref{mvt} gives
\(\|Y P_j^2\|_{2,J}\ll1\). The identity
\[
 |YP_j|=|Y|^{1/2}|YP_j^2|^{1/2}
\]
and H\"older give a bounded \(q\)-norm with
\(1/q=1/(2(2+\delta'))+1/4<1/2\).
Under the last rule in \eqref{rules}, \eqref{mvt} instead gives
\(\|Y\|_{4,J}+\|P_j\|_{6,J}\ll1\), so that \(q=12/5\) works.
Taking the minimum gain over the finitely many boxes proves the
lemma. We require no uniform lower bound for \(\delta\) as the boxes
approach the boundary of the admissible set.
\end{proof}

\section{Transfer of holomorphic moments}\label{transfer}
Fix an even smooth cutoff \(\Psi=1\) on \([-X,X]\), supported in
\((-B,B)\) for some \(X<B<1\), and put \(Q=Q_\Psi\).
For a Dirichlet polynomial in \(t\), or a finite sum of waves of both
signs, write \([\,\cdot\,]_0\) for its constant coefficient.

\begin{prop}\label{mom}
Under the sparse-gap assumption of Section~\ref{one}, for each fixed
weight \(b\) from Section~\ref{res} and each fixed polynomial \(P\)
with complex coefficients,
\begin{equation}\label{trans}
 \av\bigl(|R|^2P(W)\bigr)
   =\bigl[\,|R|^2P(Q)\,\bigr]_0+o(1).
\end{equation}
\end{prop}
\begin{proof}
By linearity it suffices to take \(P(z)=z^m\). The case \(m=0\)
follows from the diagonal argument at the end of the proof, so assume
\(m\ge1\). Measure negative frequencies by \(u=-2\pi\xi/L\), so that \(n^{-it}\)
has frequency \(v(n)\). Choose \(h>0\) so small that
\(X+4h<B\) and \(X+(m+3)h<1\).

By smooth subdivision in the prime variables write the unconjugated
\(R\) as a fixed finite sum of boxes \(R_\nu\), with all frequencies of
each box in an interval \([l_\nu,r_\nu]\subset[0,X]\) of width at most
\(h\). These intervals can be taken to be sums of the individual
support intervals. Include the constant as a box. Decompose each \(W\)
by a smooth partition on \(u\ge0\) into bounded intervals
\([l_i,r_i]\) of width at most \(h\) and a last interval starting above
\(X+2h\). Take the bounded cutoffs even after reflection, constant
near zero for the piece at the origin, and supported in \((-B,B)\).
The last multiplier is one minus their sum. We take the bounded
cutoffs to add up to one through \(X+2h\). For each of the \(m\)
factors choose one piece of the partition, and denote the resulting
functions by \(W_i=\Pi_{\psi_i}W\) for \(1\le i\le m\). The last
interval has right endpoint \(+\infty\).

\smallskip\noindent
\emph{Discarding separated frequencies.}
A tuple with \(l_\nu+\sum_{i=1}^m l_i>X+h\) contributes \(o(1)\) to
the average against \(\overline R\), whose opposite frequencies have
size at most \(X\). This includes every tuple with a last interval.
Indeed, after multiplication by \(\overline R\) the frequency support
is still separated from zero by at least \(hL/(2\pi)\). To make this
precise, take \(\vartheta\in C_c^\infty((-1,1))\) equal to one on
\([-1/2,1/2]\). Replace the weight \(w(t/T)\) by \(w_*(t)\) with
\[
 \widehat w_*(\xi)=T\widehat w(T\xi)\vartheta(4\pi\xi/(hL)).
\]
For fixed \(h\) the error is \(O_A(T^{-A})\) in ordinary \(L^1\) and
\(L^\infty\) for every \(A\). This follows by scaling and using
Schwartz decay for \(\widehat w\) and its first two derivatives.
Write
\[
 W_i=i\phi\psi_i(0)+U_i,\qquad
 \|U_i\|_{p,\R}\ll_{p,\psi_i}1\quad(1<p<\infty).
\]
These bounds follow from \eqref{Wbounds} and convolution, also for
the last multiplier by subtraction. Expanding the constants, applying
H\"older to the \(U_i\), and using the polynomial sup bounds for
\(R_\nu,R\) shows that the change of weight costs \(o(1)\).

Fix \(T\) and replace each \(U_i\) by \(U_{i,N}\) with
\(\widehat U_{i,N}(\xi)=\vartheta(\xi/N)\widehat U_i(\xi)\).
By Plancherel and compact support, \(\widehat U_{i,N}\) belongs to
\(L^2\cap L^1\). We can now convolve the Fourier transforms, treating the
constants and the Dirichlet polynomials as finite atomic measures.
The truncation does not enlarge any support. Since
\(\supp\widehat w_*\subset[-hL/(4\pi),hL/(4\pi)]\), the integral
with \(w_*\) vanishes. As \(N\to\infty\) the truncated functions
converge to \(U_i\) in \(L^{2m}(\R)\) by the approximate identity
theorem. H\"older and the rapid decay of \(w_*\) justify passing to
the limit in each product at fixed \(T\).

\smallskip\noindent
\emph{Replacing the retained tuples.}
For each remaining tuple,
\begin{equation}\label{length}
 r_\nu+\sum_{i=1}^m r_i\le X+(m+2)h<1.
\end{equation}
Set \(Q_i=Q_{\psi_i}\). Since \(r_i<1\), we can choose \(p_i>1\)
with \(p_ir_i<8/7\). Lemma~\ref{cell} gives \(W_i-Q_i\to0\) in
\(\mu_T\)-measure on \(TJ\). The \(W_i\) have all fixed finite moments
bounded there, so both \(W_i\) and \(Q_i\) are bounded in measure.
The same holds for \(R_\nu\) by Lemma~\ref{Rbound}. A telescoping
expansion of the difference of the two products now gives
\[
 U=R_\nu\prod_i W_i-R_\nu\prod_i Q_i \ \longrightarrow\ 0
 \quad\text{in measure on }TJ.
\]
Let \(2+\delta_\nu\) be an exponent furnished by Lemma~\ref{Rbound}
for \(R_\nu\). H\"older gives
\[
 \left\|R_\nu\prod_i W_i\right\|_{2,J}
 \le \|R_\nu\|_{2+\delta_\nu,J}
      \prod_i\|W_i\|_{2m(2+\delta_\nu)/\delta_\nu,J}\ll1 .
\]
We apply \eqref{MVbound} to \(R_\nu\prod_i Q_i\) as a single
Dirichlet polynomial. Its length is at most \(T^{1-\eps}\) by
\eqref{length} for some \(\eps>0\). After expanding the
constant terms, the absolute coefficient of \(n^{-it}\) is at most a
fixed multiple of \(\sum_{j=0}^m B_j(n)/\sqrt n\), where
\[
 B_j(n)=\sum_{\substack{n=k d_1\cdots d_j\\p\mid k\,\Rightarrow\,p>T^\eta}}
               \prod_{\ell=1}^j\frac{\Lambda(d_\ell)}{L}.
\]
Here we used \(|\sin(a v(d))|\le a\log d/L\).
For \(n\le T\), \(B_0(n)\le1\) and \(B_j(n)\le(\log n/L)^j\le1\)
for \(j\ge1\) by summing over arbitrary divisors and using
\(\sum_{d\mid n}\Lambda(d)=\log n\). Moreover
\[
 \sum_{n\le T}\frac{B_j(n)^2}{n}
 \le \sum_{n\le T}\frac{B_j(n)}{n}
 \le \prod_{T^\eta<p\le T}(1-p^{-1})^{-1}
      \left(\sum_{d\le T}\frac{\Lambda(d)}{dL}\right)^j\ll_{\eta,j}1 .
\]
By Cauchy--Schwarz in \(j\), the squared coefficients have bounded
sum. Thus \(\|R_\nu\prod_i Q_i\|_{2,J}\ll1\) and \(\|U\|_{2,J}\ll1\).

Let \(2+\delta\) be the exponent from Lemma~\ref{Rbound} for the
unpartitioned \(R\), and put \(q=(2+\delta)/(1+\delta)<2\).
For fixed \(\epsilon>0\) let \(E_\epsilon=\{t\in TJ:|U(t)|>\epsilon\}\).
H\"older gives
\[
 \|U\|_{q,J}^{q}
 \le |J|\epsilon^q+\|U\|_{2,J}^q\mu_T(E_\epsilon)^{1-q/2}.
\]
Letting first \(T\to\infty\) and then \(\epsilon\downarrow0\)
proves \(\|U\|_{q,J}=o(1)\). In particular
\[
 |\av(U\overline R)|
 \le\|w\|_\infty\|U\|_{q,J}\|R\|_{2+\delta,J}=o(1).
\]
The strict gain on the conjugate side makes \(1-q/2\) positive.

\smallskip\noindent
\emph{Taking the diagonal.}
In the remaining arithmetic products every unequal pair \(n,n'\),
with \(n'\le T^X\) on the conjugated side, satisfies
\[
 |\log(n/n')|\ge\log(1+1/n')\ge(2n')^{-1}\ge\tfrac12T^{-X}.
\]
Thus \(\widehat w(T\log(n/n')/(2\pi))\ll_A T^{-A(1-X)}\), which
absorbs the polynomial growth of the coefficient sums on taking \(A\)
large. The diagonal has weight \(\int w=1\).
All diagonal frequencies on the negative side have total at most
\(X\). Their individual sizes are therefore at most \(X\), and no
discarded tuple contributes. The bounded cutoffs add to one there,
as does \(\Psi\). Summing gives \eqref{trans}.
\end{proof}

\section{A finite polynomial test and its diagonal}\label{test}
For a function of the ordered vector write
\[
 \int_{\cA_{\eta,X}} G(\mathbf u)\dd\omega
 =G(\varnothing)+
 \sum_{k\ge1}\int_{\substack{\mathbf u\in\cA_{\eta,X}\\|\mathbf u|=k}}
    G(\mathbf u)\prod_{i=1}^k\frac{\dd u_i}{u_i},
\]
where \(|\mathbf u|\) denotes the number of coordinates. This is a finite
sum. In integrals over all ordered vectors of total \(<X\) the same
measure, with the same atom, is understood.

\begin{prop}\label{sign}
Under the sparse-gap assumption of Section~\ref{one}, for every
\(0<\eta<X<1\) one has
\begin{equation}\label{sineq}
 \int_{\cA_{\eta,X}} \sin\bigl(a(1+2x)\bigr)\dd\omega\ \ge 0 .
\end{equation}
More generally, let \(\mathcal F\subseteq\cA_{\eta,X}\) contain the
empty vector and be closed under deletion of coordinates. Suppose
that the boundary on each nonempty component has measure zero.
For any fixed real \(\tau\), the weight
\(b(\mathbf u)=(1+\tau x)\one_{\mathcal F}(\mathbf u)\)
satisfies \(\im E_b(\pi)\ge0\), with \(E_b\) defined by \eqref{gen}.
\end{prop}

\begin{proof}
For a fixed polynomial \(P\), let \(D_b(P)\) be the limit of the
constant coefficient in \eqref{trans} as \(T\to\infty\).
We compute these limits together using a generating variable \(s\).
Writing \(\mathbf u_J\) for a subvector, \(x_J=\sum_{j\in J}u_j\),
the resulting entire function is
\begin{align}
 E_b(s)&=\sum_{m=0}^\infty D_b(z^m)\frac{s^m}{m!}\notag\\
 &=\e^{i\phi s}\int_{\cA_{\eta,X}}
 b(\mathbf u)\e^{iax}
 \sum_{J\subseteq\{1,\ldots,k\}} b(\mathbf u_J)\e^{-iax_J}
     \prod_{j\notin J}\left(\frac{2is}{\pi}\sin(a u_j)\right)
       \dd\omega .\label{gen}
\end{align}
To justify this coefficient by coefficient, fix the integer \(n\) on
the conjugated side of \eqref{resdef}. On the diagonal the starting
integer on the other side divides \(n\), so corresponds to \(J\).
Squarefreeness permits only distinct primes in the remaining factors
of \(Q\). Their orderings cancel the factorial in the exponential,
and the two M\"obius signs supply a minus sign for each added prime.
The factor \(1/n\) gives the ordered product measure by Mertens'
formula \(\sum_{T^v<p\le T^w}1/p\to\log(w/v)\) for \(0<v<w\).
The ordering is already imposed by the coordinates, and any repeated
prime in the limiting product measure costs
\(O_{\eta,X}(\sum_{p>T^\eta}p^{-2})=o(1)\).
The nonconstant part of \(Q\) can occur at most \(\lfloor X/\eta\rfloor\)
times on any such diagonal. This proves existence of each limit
and \eqref{gen}. In particular the entire function is an exponential
times a polynomial. We have taken no exponential moment of \(W\).

For \(0<r<\pi\) and an integer \(m\ge0\), form the real polynomial
\[
 P_{m,r}(z)=\sum_{\ell=0}^{2m}r^\ell[s^\ell]\,
                \frac{\e^{sz}-1}{\sin s}.
\]
The singularity at \(s=0\) is removable. For real \(v\),
\begin{equation}\label{poly}
 \im P_{m,r}(v)=0,\qquad
 \im P_{m,r}(v+i)=\sum_{\ell=0}^{2m}\frac{(rv)^\ell}{\ell!}>0 .
\end{equation}
The second identity follows by taking imaginary parts for real \(s\).
For \(rv<0\) the omitted Taylor remainder of the exponential is negative,
and for \(rv\ge0\) positivity is immediate.
For the exceptional set \(E=\{t\in TJ:F(t)\ge2\}\), take
\(p=1+\delta/2\) with \(\delta\) as in Lemma~\ref{Rbound} and
\(v>p/(p-1)\). For each fixed polynomial \(P\),
\[
 \int_E |R|^2|P(W)|\dd\mu_T
 \le \|R\|_{2p,J}^2\|P(W)\|_{v,J}\mu_T(E)^{1-1/p-1/v}=o(1)
\]
by \eqref{Wbounds}. For almost every \(t\in TJ\setminus E\) we have
\(\im W(t)=F(t)\in\{0,1\}\). Since \(w\ge0\), Proposition~\ref{mom}
and \eqref{poly} now give \(\im D_b(P_{m,r})\ge0\).

At this point the limit in \(T\) has already been taken. By linearity
and \eqref{gen},
\[
 D_b(P_{m,r})=\sum_{\ell=0}^{2m}r^\ell[s^\ell]
       \frac{E_b(s)-E_b(0)}{\sin s}
 \ \longrightarrow\ \frac{E_b(r)-E_b(0)}{\sin r}
 \quad(m\to\infty).
\]
Indeed the quotient is analytic for \(|s|<\pi\) after removing the
singularity at zero. Since \(E_b(0)\) is real and \(\sin r>0\), this
proves \(\im E_b(r)\ge0\). We let \(r\uparrow\pi\) by continuity of
\(E_b\), obtaining \(\im E_b(\pi)\ge0\).

Finally approximate \(\one_{\mathcal F}\) almost everywhere by
box weights \(0\le b_\nu\le1\) with value one at the atom. Partition
the coordinate axes into dyadic cells. Retain the boxes with closures
in the interior of \(\mathcal F\) satisfying the strict endpoint
conditions of Section~\ref{res}. Their union exhausts this interior
up to null sets as the mesh tends to zero. Use smooth cutoffs equal
to one off boundary layers of summable total measure. The hypothesis
on the boundary gives almost everywhere convergence on each component.
By Fubini the convergence holds simultaneously for all subvectors.
Dominated convergence in \eqref{gen} applies with \(\eta\)
fixed. The weights \((1+\tau x)b_\nu\) are also allowed. Indeed,
multiplication by \(u_j\) changes just the \(j\)-th smooth factor
of each box, and \(|1+\tau x|\le 1+|\tau|X\).
The same argument gives \(\im E_b(\pi)\ge0\) for the asserted
linear weight. In this passage the limit in \(T\) precedes the
approximation, so the exponent in Lemma~\ref{Rbound} may depend
on the box weights.

For \(\mathcal F=\cA_{\eta,X}\) and \(\tau=0\), every subvector
of a vector in \(\mathcal F\) also belongs to \(\mathcal F\). The inner
sum at \(s=\pi\) becomes
\[
 \prod_{j=1}^k\bigl(\e^{-iau_j}+2i\sin(a u_j)\bigr)=\e^{iax}.
\]
Its product with \(\e^{ia}\e^{iax}\) has imaginary part
\(\sin(a(1+2x))\). This proves \eqref{sineq}.
\end{proof}

\section{The unrestricted measure and the first rejection}\label{loss}
For \(\eta>0\) let \(M_\eta\) be the pushforward by total sum of
\(\dd\omega\) on all decreasing vectors with coordinates \(>\eta\),
without an upper cutoff or the tests \eqref{rules}. Set
\[
 C_\eta=\exp\left(\int_\eta^\infty\e^{-u}\frac{\dd u}{u}\right).
\]
The measure \(\e^{-x}\dd M_\eta(x)/C_\eta\) is a probability measure.
Ordering the \(k\) variables supplies the factor \(1/k!\) in its
Laplace transform, which for \(s\ge0\) is
\[
 \exp\left(\int_\eta^\infty
        (\e^{-(1+s)u}-\e^{-u})\frac{\dd u}{u}\right)
      \longrightarrow\frac{1}{1+s}.
\]
The continuity theorem for Laplace transforms gives weak convergence
of the tilted probability measures to \(\e^{-x}\one_{[0,\infty)}(x)\dd x\).
On every compact interval we may undo the tilt by the bounded factor
\(\e^x\). The endpoints carry no limiting mass. In particular
\(M_\eta([0,X])/C_\eta\le\e^X\), and the normalized unrestricted
integral tends to
\begin{equation}\label{base}
 I_\phi(X)=\int_0^X \sin(a(1+2x))\dd x
          =\frac{\cos a-\cos(a(1+2X))}{2a}.
\end{equation}

For the parameters in this section and Section~\ref{cert}, \(1<\phi(1+2d)\) and
\(\phi(1+2X)<2\). The sine is negative on \([d,X]\).
A vector of total \(x<X\) first rejected at step \(j\) has
\(S_j+u_j\ge1\). Thus \(u_j>1-X\), and \(S_j\ge d\).
For \(j=1\) use the first-coordinate test, and for \(j\ge2\)
use \(S_j\ge j u_j\ge j(1-S_j)\), whence \(S_j\ge j/(j+1)\).
For a genuinely rejected prefix of sum \(s=S_j\), the remaining
sum is less than \(X-s<1-s\le u_j\). Thus the remaining entries
are automatically smaller than \(u_j\). The normalized contribution
removed from the negative part converges to
\begin{equation}\label{G}
 G(s)=\int_s^X -\sin(a(1+2x))\dd x\quad(d\le s<X),
 \qquad G(s)=0\quad(s\ge X).
\end{equation}
Indeed, before taking the limit, the contribution of the unrestricted
tail for \(s<X\) is
\[
 C_\eta^{-1}\int_{[0,X-s)}-\sin(a(1+2s+2v))\dd M_\eta(v).
\]
This tends to \(G(s)\) and is bounded by \(\e^X\). Write \(\mathcal P_j\)
for the ordered prefixes with \(S_j<X\) that pass \eqref{rules} up to
step \(j-1\) and fail at \(j\), and set
\[
 L_j=\int_{\mathcal P_j} G(S_j)\prod_{i=1}^j\frac{\dd u_i}{u_i}.
\]
Each coordinate exceeds \(1-X\), so only finitely many \(j\) occur
and for \(\eta<1-X\) the prefix regions are independent of \(\eta\).
Grouping by the unique first failure and applying dominated
convergence, we obtain
\begin{equation}\label{lossbound}
 \lim_{\eta\downarrow0} C_\eta^{-1}
 \int_{\cA_{\eta,X}}\sin(a(1+2x))\dd\omega
 = I_\phi(X)+\sum_{j\ge1} L_j .
\end{equation}
The plus sign occurs because every removed vector contributes a
negative sine. A negative right-hand side contradicts \eqref{sineq}.
In Section~\ref{cert} we choose the mesh so that the same ordering
of the tail holds at the first failure of a rounded test.

\subsection{A calculation by hand for 9/16}
Take \(\phi=9/16\) and \(X=6/7\). We may use \(G(s)\le X-s\) for \(s<X\).
The loss at step one is at most
\[
 L_1\le\int_d^X(X-u)\frac{\dd u}{u}
    =X\log(X/d)-X+d<0.06183 .
\]
At step two, if \(u_1<1/2\), failure requires \(u_2\ge1/3\).
Bound \(1/(u_1u_2)\) by \(9\), and integrate on half the triangle
\(u_1,u_2\ge1/3,\ u_1+u_2<X\). If \(u_1\ge1/2\), use
\(u_2\ge(1-u_1)/2\) and \(1/(u_1u_2)\le2/(1-X)\). These give
\[
 \begin{aligned}
 L_2&\le \frac34(X-2/3)^3+
 \frac{2}{1-X}\int_{1/2}^{2X-1}
             \frac{(X-(1+u)/2)^2}{2}\dd u\\
 &=\frac34(X-2/3)^3+\frac{2(X-3/4)^3}{3(1-X)}<0.01093 .
 \end{aligned}
\]
For \(j\ge3\) and fixed sum \(s\), all coordinates are at least
\(1-s\). The simplex, ordered and sliced with respect to \(\dd s\),
has volume \(((j+1)s-j)^{j-1}/(j!(j-1)!)\) when \(s\ge j/(j+1)\).
This follows by subtracting \(1-s\) from each coordinate on that
slice. Bounding the reciprocal product by \((1-X)^{-j}\) yields
\[
 \sum_{j\ge3}L_j\le
 \sum_{j=3}^{5}
 \frac{(j+1)^{j-1}(X-j/(j+1))^{j+1}}
      {(1-X)^j j!(j+1)!}<0.00509 .
\]
There is no step \(j\ge6\) with \(j/(j+1)<X\).
Finally \(I_{9/16}(6/7)<-0.07898\). For example, write the two
cosines in \eqref{base} as \(-\sin(\pi/16)\) and
\(\sin(3\pi/112)\), and use the alternating sine series through
the negative term of degree seven. For the logarithm in \(L_1\) use
\[
 \log(3/2)\le 2\sum_{k=0}^8\frac{5^{-2k-1}}{2k+1}
                 +\frac{2}{19\cdot5^{19}(1-5^{-2})}.
\]
The four strict upper bounds just obtained sum to \(-0.00113\).
This proves the local assertion at \(9/16\).

\section{A linear weight and the bound 0.541875}\label{cert}
We keep the signs of the contributions from the excluded prime
factors. At the first rejection we can integrate over the remaining
factors without any further ordering constraint. We give a direct
calculation at \(867/1600\), followed by two checks on the summation
and a comparison with a slightly longer window.

\subsection{Marking a prime factor}
Write \(\sigma(x)=\sin(a+2ax)\). Let \(\mathcal F\) satisfy
Proposition~\ref{sign} and put \(b=(1+\tau x)\one_{\mathcal F}\).
For \(\mathbf u\in\mathcal F\) every subvector belongs to
\(\mathcal F\).
Combining the phases in \eqref{gen} and writing \([k]=\{1,\ldots,k\}\)
gives the identity
\[
 \sum_{J\subseteq[k]}(1+\tau x_J)
      \prod_{j\notin J}(\e^{2iau_j}-1)
   =\e^{2iax}\left(1+\tau\sum_{j=1}^k u_j\e^{-2iau_j}\right).
\]
Indeed the coefficient of \(\tau u_j\) is the sum over subsets
containing \(j\), so only the other coordinates enter its product.
Consequently
\begin{equation}\label{marked}
 \im E_b(\pi)=\int_{\mathcal F}(1+\tau x)
       \left(\sigma(x)+\tau\sum_{j=1}^k u_j\sigma(x-u_j)\right)\dd\omega.
\end{equation}
Let \(I(\mathbf u)\) consist of all \(v>\eta\) whose insertion into
\(\mathbf u\), in decreasing order, gives a vector in \(\mathcal F\).
Delete the marked coordinate \(v=u_j\) from the second term.
Its position on reinsertion is unique off the coincidence sets,
and \(v\) cancels the denominator in \(\dd v/v\). Hence
\begin{equation}\label{insert}
 \im E_b(\pi)=
 \int_{\mathcal F}\left((1+\tau x)\sigma(x)
    +\tau\sigma(x)\int_{I(\mathbf u)}(1+\tau(x+v))\dd v\right)\dd\omega .
\end{equation}

\subsection{The first rejected prefix}
Our parameters are
\[
 \phi=\frac{867}{1600}=0.541875,\qquad \tau=1,\qquad
 M=3500,\quad K=60,\quad X=1-\frac KM=\frac{172}{175}.
\]
Fix \(0<\eta<K/M\). In a decreasing vector with coordinates
\(u_i>\eta\) and total \(x<X\), test only the initial coordinates
\(u_i>K/M\). Assign to each the index \(k_i=\lceil Mu_i\rceil\).
At step \(j\) put \(k=k_j\), \(y=\sum_{i\le j}k_i\), and accept if
\begin{equation}\label{signedrule}
 y+k\le M\quad\text{or}\quad
 (y=k,\ 7k\le4M)\quad\text{or}\quad
 (2(y-k)\le M,\ 3k\le M).
\end{equation}
Define \(\mathcal B_\eta\) to consist of the empty vector and the
vectors passing all these tests with \(Mu_i\notin\mathbb Z\) for
every \(i\). Removing the bin endpoints changes no integral.
For each tested coordinate \(Mu_i<k_i\), so every accepted step
satisfies the strict conditions in the corresponding alternative
of \eqref{rules}. At an untested step \(S_j+u_j\le x+K/M<1\).
Deleting an earlier coordinate decreases the running sum, and a
retained first coordinate stays first. Hence \(\mathcal B_\eta\)
is closed under deletion. Its boundary for fixed \(\eta\) is
contained in finitely many hyperplanes. Proposition~\ref{sign}
applies with
\[
 b(\mathbf u)=(1+x)\one_{\mathcal B_\eta}(\mathbf u).
\]

Consider a first rejected prefix \(P=(u_1,\ldots,u_r)\), with
sum \(s\), last index \(k\) and index sum \(y\). If \(s<X\) then
\(r<M/K\le K\), so \(y<Ms+r<M-K+r\le M\).
Conversely, every prefix with \(y\le M\) has
\(r\le M/(K+1)<K\). Since rejection implies \(y+k\ge M+1\),
\begin{equation}\label{tailorder}
 s+u_r>\frac{y+k-r-1}{M}\ge1-\frac rM\ge X .
\end{equation}
Thus every decreasing tail of total less than \(X-s\) has all
coordinates below \(u_r\). In particular, there is no further
ordering constraint between the prefix and the tail.

\subsection{Integration over the remaining factors}
Put \(\kappa=2a\), \(\gamma(x)=a+\kappa x\),
\(g(u)=u\e^{-i\kappa u}\) and \(h=\sum_{u\in P}g(u)\).
For \(s<X\) define
\begin{align*}
 J(s)&=\int_s^X(1+x)\e^{i\gamma(x)}\dd x
 =\left[\e^{i\gamma(x)}\left(\frac{1+x}{i\kappa}
                                 +\frac1{\kappa^2}\right)\right]_s^X,\\
 V(s)&=(X-s)\bigl(1+(X+s)/2\bigr),\\
 H(s)&=\im J(s)+\frac{V(s)\cos\gamma(s)-\Re J(s)}{\kappa},\qquad
 L(s,h)=H(s)+\im(J(s)h).
\end{align*}
Set these functions equal to zero for \(s\ge X\).

Extend the integrand on the right of \eqref{marked} to all decreasing
vectors of total \(<X\) with entries \(>\eta\). For a fixed prefix
of sum \(s<X\), integrate this expression over the unrestricted tail
and divide by \(C_\eta\). As \(\eta\downarrow0\), the unmarked term
and the terms marked in the prefix give
\[
 \int_s^X(1+x)\bigl(\sigma(x)+\im(\e^{i\gamma(x)}h)\bigr)\dd x
\]
by Section~\ref{loss}. When the mark lies in the tail, delete its
coordinate \(v\) and let \(z\) be the remaining tail sum. Its factor
\(v\) cancels the denominator in the measure. By \eqref{tailorder}
the contribution is
\[
 \int_{[0,X-s)}\int_{\eta<v<X-s-z}
       (1+s+z+v)\sigma(s+z)\dd v\,\frac{\dd M_\eta(z)}{C_\eta}
 \ \longrightarrow\ \int_s^X(1+x)\int_s^x\sigma(t)\dd t\dd x .
\]
Indeed the inner integral changes by \(O(\eta)\) on lowering its
cutoff to zero. In the limit put \(t=s+z\), \(x=t+v\).
Since \(\int_s^x\sigma(t)\dd t=(\cos\gamma(s)-\cos\gamma(x))/\kappa\),
the two contributions sum to \(L(s,h)\). The empty prefix gives the
full integral \(H(0)\) by the same calculation.

Let \(\mathcal P\) be the set of nonincreasing index sequences
with entries \(>K\), sum \(y\le M\), and first failure of
\eqref{signedrule} at the last entry. For \(\mathbf k\in\mathcal P\)
write \(\Omega_{\mathbf k}\) for the ordered prefixes in those bins,
without any restriction on \(s\). Partitioning the excluded vectors
by the first failure gives the identity
\begin{equation}\label{signedidentity}
 \lim_{\eta\downarrow0}\frac{\im E_b(\pi)}{C_\eta}
 = H(0)-\sum_{\mathbf k\in\mathcal P}
             \int_{\Omega_{\mathbf k}} L(s,h)\dd\omega(P).
\end{equation}
There are finitely many index sequences. On the part with \(s<X\)
all normalized tail integrals are bounded by a constant times
\(\e^X\), and every prefix coordinate exceeds \(K/M\).
Dominated convergence therefore applies. The extension by zero at
\(s\ge X\) lets us use the full bins, including those meeting \(s=X\).

\subsection{Error within a bin}\label{binerr}
For a fixed index sequence let \(m_k\) count its entries equal to
\(k\). Its mass and the midpoint of bin \(k\) are
\[
 W_{\mathbf k}=\prod_{k>K}\frac{w_k^{m_k}}{m_k!},\qquad
 w_k=\log\frac{k}{k-1},\qquad t_k=\frac{k-1/2}{M}.
\]
Even when the final entry causes rejection, the test only sees the
indices. Thus the entire ordered region within each bin is used.
For symmetric functions we can take expectations with independent
coordinates of law \(\dd u/(u w_k)\) on the corresponding bins,
then multiply by \(W_{\mathbf k}\).

For a single such coordinate write \(t=t_k\). Integration over its
bin gives
\[
 \int\frac{u-t}{u}\dd u=-\int\frac{(u-t)^2}{tu}\dd u,\qquad
 \int\frac{\dd u}{u}\ge\frac1{Mt}.
\]
The first identity uses \(\int(u-t)\dd u=0\), and the inequality
follows by convexity. Since \(u>K/M\) and
\(\int(u-t)^2\dd u=1/(12M^3)\), it follows that
\[
 |\E u-t|\le\frac{1}{12KM},\qquad
 \E(y/M-s)\le\frac rM\left(\frac12+\frac1{12K}\right).
\]

Set \(b_0=\min(y/M,X)\), \(h_0=\sum_{i=1}^r g(t_{k_i})\).
First hold \(h\) fixed. For \(s\le z\le b_0\) and \(s<X\), the
integral representation and \(|h|\le s\) yield
\[
 |\partial_z L(z,h)|\le(1+z)(1+|h|)+V(z)
                    \le (1+z)^2+V(z)\le4
\]
with a one-sided derivative at \(X\). For \(s\ge X\) both values
vanish. Thus the cost of replacing \(s\) by \(b_0\) is at most
\(4\E(y/M-s)\). Next \(L(b_0,h)\) is real affine in \(h\).
Taylor's theorem, \(|g'|\le4.5\), \(|g''|\le20\) and
\(|u-t|\le1/(2M)\) give
\[
 |\E g(u)-g(t)|\le\frac{4.5}{12KM}+\frac{20}{8M^2}.
\]
Using \(|J|\le3/2\) we obtain
\begin{equation}\label{cellerror}
 \left|\E L(s,h)-L(b_0,h_0)\right|
 \le\frac rM\left[4\left(\frac12+\frac1{12K}\right)
      +\frac32\left(\frac{4.5}{12K}+\frac{20}{8M}\right)\right]
 <\frac{2.1r}{M}.
\end{equation}
In particular, this estimate requires no independence between \(s\)
and \(h\). All expectations here are taken before imposing \(s<X\).

\subsection{Summing the signed contributions}\label{signedrec}
For each index sum keep the integrals of
\[
 1,\qquad r,\qquad r+\Re h_0,\qquad r+\im h_0
\]
over the corresponding prefixes. Write the resulting vector as
\(U=(W,R,C,S)^{\mathsf T}\). All four entries are nonnegative.
Start with the empty prefix of mass one. Process bins in the order
\(M,M-1,\ldots,K+1\), keeping the old entries for the choice of
zero factors from the current bin. Put \(c_k=1+\Re g(t_k)\),
\(s_k=1+\im g(t_k)\) and
\[
 T_k U=(W,\, R+W,\, C+c_kW,\, S+s_kW)^{\mathsf T}.
\]
Starting at an old sum \(s_0\), take \(U_0=U\) and successively form
\[
 U_j=\frac{w_k}{j}T_k U_{j-1},\qquad y=s_0+jk,\qquad j=1,2,\ldots .
\]
Stop if \(y>M\). Otherwise add \(U_j\) to the next array at
\(y\) if \eqref{signedrule} holds. On the first failure add it to
a separate terminal array at \(y\) and stop. Decreasing order of
\(s_0\) permits updating the array in place. The factor \(1/j\)
gives the required \(1/m_k!\) when a run ends. Induction on the
bins shows that the terminal array accounts for every sequence in
\(\mathcal P\) exactly once.

Write \(U_y=(W_y,R_y,C_y,S_y)^{\mathsf T}\) for a terminal row.
For \(b_0=\min(y/M,X)\) put \(J_R+iJ_I=J(b_0)\). Its signed
contribution to \eqref{signedidentity}, after the replacement
in \eqref{cellerror}, is
\begin{equation}\label{signedrow}
 -H(b_0) W_y+(J_I+J_R)R_y-J_I C_y-J_R S_y.
\end{equation}
For \(y\ge MX\) this is zero. We still include those rows in
the error \(2.1\sum_y R_y/M\).

\paragraph{Rational enclosures.}
The calculation in \texttt{Small\_Gaps\_Signed.py} uses \(Q=10^{14}\).
For \(d_k=2k-1\) we have
\[
 0\le w_k-2\sum_{j=0}^3\frac{d_k^{-2j-1}}{2j+1}
       \le\frac{2}{9d_k^7(d_k^2-1)}
\]
by the power series for the inverse hyperbolic tangent. In
Machin's identity \(\pi=16\arctan(1/5)-4\arctan(1/239)\),
12 and 13 terms in the alternating series give
\(0<\pi_0-\pi<10^{-11}\), where \(\pi_0=3.14159265359\).
Use \(\pi_0\) for \(\pi\) and Taylor polynomials through degree 34
for the sines and cosines, rounding each polynomial value down to
a multiple of \(Q^{-1}\). The arguments are below \(5.2\).
Including the change of argument, the error in each trigonometric
value is bounded by
\[
 5.2^{35}/35!+3\cdot10^{-11}+Q^{-1}<10^{-9}.
\]
Enlarge the approximations to \(c_k,s_k\) by \(10^{-9}\) on
both sides. Round the endpoints for \(w_k,c_k,s_k\) outwards to
multiples of \(Q^{-1}\). The lower endpoints are nonnegative.
Compute separate lower and upper arrays, rounding each component of
\(U_j\) down or up, respectively, after the complete update. This
encloses every exact entry by monotonicity. A zero lower bound for
\(W\) permits discarding the entire lower contribution. A zero
upper bound implies that there are no prefixes in the row.

Use the rational trigonometric values and \(2\phi\pi_0\) in place
of \(\kappa\) to compute \(\widetilde J,\widetilde H\) from the
formulas above. In each real component of the primitive for \(J\)
the sum of the absolute trigonometric coefficients is at most
\(1/9+2/3\), since \(\kappa>3\). The sum of the absolute derivatives
of these coefficients with respect to \(\kappa\) is at most
\(2/27+2/9\), and the change in \(\kappa\) is less than
\(2\cdot10^{-11}\). Each component of \(J\) thus has error below
\(2\cdot10^{-9}\). Using \(V\le3/2\) and \(|J|\le3/2\) gives
\(|\widetilde H-H|<\epsilon_0=10^{-8}\).
With the approximate coefficients in \eqref{signedrow}, choose the
upper or lower endpoint of each entry according to its coefficient's
sign. Since \(|C_y-R_y|,|S_y-R_y|\le R_y\), the remaining error in
all terminal rows is at most
\(\epsilon_0\sum_y(W_y+2R_y)\).

\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Upper bound\\
\midrule
Prefix mass \(\sum_y W_y\) & \(0.984808912455\)\\
Length-weighted mass \(\sum_y R_y\) & \(1.942118507477\)\\
\midrule
Unrestricted integral \(\widetilde H(0)+\epsilon_0\) & \(-0.218834547857\)\\
Sum of \eqref{signedrow} with approximate coefficients & \(0.217470299111\)\\
Error in \eqref{cellerror} summed over all rows & \(0.001165271105\)\\
Error in the terminal coefficients & \(0.000000048691\)\\
\midrule
Sum of the last four terms before display rounding & \(-0.000198928952\)\\
\bottomrule
\end{tabular}
\end{center}
All displayed bounds are rounded towards \(+\infty\). In particular,
\begin{equation}\label{linmargin}
 \lim_{\eta\downarrow0}\frac{\im E_b(\pi)}{C_\eta}
 \le -0.000198928952<0.
\end{equation}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
If the local lower bound failed for some \(c>1\), there would be
a sequence as in Section~\ref{one}. Proposition~\ref{sign} would
give \(\im E_b(\pi)\ge0\) for every fixed \(\eta\), contradicting
\eqref{linmargin}.

For either \(\phi=867/1600\) or \(\phi=9/16\), fix \(\eta>0\)
small enough that \(\im E_b(\pi)<0\), using respectively the
linear weight above or the constant weight in Section~\ref{loss}.
With this cutoff and weight fixed, the finite sum of integrals
in \eqref{gen} is continuous in \(\phi\). Thus the sign persists
for some \(1/2<\phi'<\phi\), giving the local result for \(\phi'\).
For large \(T\),
\[
 \frac{2\pi\phi'}{\log(T/2)}<\frac{2\pi\phi}{\log T}.
\]
Taking \(c=2\) on \([T/2,T]\) and using \(N(T)\sim T\log T/(2\pi)\)
proves \(D(\phi)>0\). The numerical margin in \eqref{linmargin}
bounds the normalized test integral and gives no explicit value for
the proportion of small gaps.
\end{proof}

\subsection{A reverse summation}\label{signedreverse}
We check the summation by propagating linear forms on the four
entries instead of their masses. This uses the same bins, integral
formulas and error estimates. Let \(D_y\) be the row of approximate
coefficients in \eqref{signedrow} plus
\[
 \bigl(\epsilon_0,\ 2\epsilon_0+2.1/M,\ 0,\ 0\bigr)
\]
if \(y\le M\), and set \(D_y=0\) for \(y>M\).
Let \(F_k(s_0)\) be the row giving the future contribution from
bins \(k,\ldots,K+1\), after a prefix of index sum \(s_0\) from
larger bins. Start with \(F_K(s_0)=0\). A reachable starting sum
is either zero or strictly greater than \(k\). If \(s_0+k>M\)
no positive extension contributes, so \(F_k(s_0)=F_{k-1}(s_0)\).
For the remaining states let \(m\) be the largest number of
successive acceptances in this bin.
It is the maximum of the applicable entries
\[
 0,\qquad \left\lfloor\frac{M-s_0}{k}\right\rfloor-1,\qquad
 1\ \ (s_0=0,\ 7k\le4M),\qquad
 1+\left\lfloor\frac{M-2s_0}{2k}\right\rfloor\ \ (3k\le M).
\]
Indeed each test in \eqref{signedrule} holds on an initial segment
of the positive run lengths. Set \(P_{m+1}=D_{s_0+(m+1)k}\) and use
\[
 P_j=F_{k-1}(s_0+jk)+\frac{w_k}{j+1}P_{j+1}T_k
 \quad(j=m,\ldots,0),\qquad F_k(s_0)=P_0.
\]
The two terms correspond to ending the run and appending one more
entry. For a row \((A,B,C,D)\), multiplication on the right by
\(T_k\) gives \((A+B+c_kC+s_kD,B,C,D)\). Nonnegativity of the
matrix preserves componentwise upper bounds. For each uncertain
scalar factor choose its upper endpoint for a nonnegative multiplier
and its lower endpoint otherwise. Round \(D_y\) and every updated
row upwards to multiples of \(Q^{-1}\). Process \(s_0\) in increasing
order so that all positive extensions still use the previous layer.
This gives
\[
 \widetilde H(0)+\epsilon_0+F_M(0)(1,0,0,0)^{\mathsf T}
 \le -0.000198935595.
\]
The two summations use the same bin and phase estimates. We next
check the sign by integrating the marks within each bin.

\subsection{Direct integration of the marked coordinates}\label{directmark}
We give a second evaluation of \eqref{signedidentity} at
\(\phi=867/1600\). It uses the same first failures. We integrate \(g\)
over each bin and evaluate \(H,J\) by quadrature.
Changing the order of integration in the tail term gives
\[
 H(z)=\int_z^X \left(1+X+\frac{X^2-t^2}{2}\right)
                   \sin\gamma(t)\dd t,\qquad
 J(z)=\int_z^X(1+t)\e^{i\gamma(t)}\dd t
 \quad(0\le z\le X).
\]
For each index sum retain the integrals of the four functions
\[
 1,\qquad s,\qquad s+\Re h,\qquad s+\im h .
\]
Write the resulting entries as \(W,U,A,B\), respectively. They are
nonnegative since \(|h|\le s\). On \(I_k=((k-1)/M,k/M)\) put
\[
 d=M^{-1},\qquad c=\int_{I_k}(1+\cos\kappa u)\dd u,\qquad
 f=\int_{I_k}(1-\sin\kappa u)\dd u .
\]
Use the same stopping rule as in Section~\ref{signedrec}. At the
\(j\)-th occurrence of \(k\), with \(w=w_k\), replace the four entries by
\[
 \frac1j\bigl(wW,\ wU+dW,\ wA+cW,\ wB+fW\bigr).
\]
Indeed the factor \(u\) in the mark cancels the denominator in
\(\dd u/u\). For a run of \(j\) equal indices the integrands are
symmetric on the full product of the bins. Dividing the product
integral by \(j!\), compared with \((j-1)!\) at the previous step,
gives \(1/j\). The calculation uses the full bins before imposing
the restriction on \(s\).

For a terminal row of sum \(y\) put \(z_y=\min(y/M,X)\) and
\(J_R+iJ_I=J(z_y)\). Holding \(h\) fixed and moving \(s\) to
\(z_y\) gives the row
\[
 -H(z_y)W_y+(J_I+J_R)U_y-J_I A_y-J_R B_y .
\]
By Section~\ref{binerr} the total absolute error is at most
\[
 4\sum_{y\le M}\bigl((y/M)W_y-U_y\bigr).
\]
For \(s\ge X\) both values vanish. The sum still includes the rows
with \(y\ge MX\), since their bins may contain points with \(s<X\).

\paragraph{Rational quadrature.}
In \texttt{Small\_Gaps\_Direct.py} we take
\(\pi_1=3.14159265358979\). Using 36 and 37 terms for each arctangent
in \(\pi/4=\arctan(1/2)+\arctan(1/3)\) gives
\(0<\pi-\pi_1<10^{-14}\). Evaluate the Taylor polynomials of degree
34 by integer arithmetic and round down to multiples of \(10^{-17}\).
The error per sine or cosine is at most
\[
 5.2^{35}/35!+3\cdot10^{-14}+10^{-17}<\epsilon=10^{-11}.
\]
For each of \(H,\Re J,\im J\) the second derivative of the integrand
has modulus below \(48\), since \(\kappa<7/2\) and
\(1+7+(5/2)(7/2)^2<48\). The composite trapezoidal rule of step
\(1/M\) therefore gives an error at most
\[
 (5/2)\epsilon+4/M^2<e_0=1/2000000
\]
in each integral. For \(c,f\) a single trapezoid gives error at most
\((\epsilon+2/M^2)/M\), since the second derivatives have modulus
below \(24\). For the bin mass we use
\[
 0\le w_k-\sum_{j=1}^9\frac{1}{jk^j}
 \le \frac{1}{10k^9(k-1)}.
\]
Clip the lower endpoints for \(c,f\) at zero and round the bin
factors and each updated entry outwards to multiples of \(10^{-15}\).
The update has nonnegative coefficients. For the terminal rows,
take endpoints according to the signs of the approximate coefficients.
As \(|A_y-U_y|,|B_y-U_y|\le U_y\le W_y\), the error in the three
tail integrals, including \(H(0)\) once, is at most
\(e_0(1+3\sum_y W_y)\).

\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Quantity at \(867/1600\) & Enclosure or upper bound\\
\midrule
\(H(0)\), including its quadrature error
  & \([-0.218835028900,-0.218834028899]\)\\
Sum of rows with trapezoidal coefficients
  & \([0.217470246901,0.217470326830]\)\\
\(\sum_y((y/M)W_y-U_y)\) & \(0.000277514397\)\\
Cost of moving the lower limits & \(0.001110057586\)\\
\(e_0(1+3\sum_y W_y)\) & \(0.000001977214\)\\
\bottomrule
\end{tabular}
\end{center}
Adding the row interval to the unrounded trapezoidal value at zero
and allowing for both errors in either direction gives
\[
 -0.002476316797
 \ \le\ \lim_{\eta\downarrow0}\frac{\im E_b(\pi)}{C_\eta}
 \ \le\ -0.000252167270.
\]

\subsection{Comparison with a longer window}\label{windowcheck}
One can also deduce the required sign from the calculation at
\(p=271/500\). Keep the family \(\mathcal B_\eta\) and the weight
\(1+x\) fixed. At window length \(v\) write the normalized expression
in \eqref{insert} as
\[
 \mathcal J_\eta(v)=\frac1{C_\eta}\int_{\mathcal B_\eta}
 B_\eta(\mathbf u)\sin\bigl(\pi v(1+2x)\bigr)\dd\omega,\qquad
 B_\eta(\mathbf u)=1+x+\int_{I(\mathbf u)}(1+x+t)\dd t .
\]
The factor \(B_\eta\) does not depend on \(v\). As \(I(\mathbf u)
\subset(0,X-x)\), we have
\[
 0\le B_\eta(\mathbf u)\le 1+X+\frac{X^2-x^2}{2}
 <2.47-\frac{x^2}{2}.
\]
Let \(q=867/1600\). Integrate the derivative from \(p\) down to
\(q\), keeping only the part with negative cosine for an upper bound.
Write \(t=v(1+2x)\). Since \(p(1+2X)<2\), the only contributing
range lies in \([1/2,3/2]\). For \(t\ge1\) we have
\(x\ge(1/p-1)/2>2/5\), saving at least \(2/25\) in the last bound.
Enlarging to all vectors and using Section~\ref{loss} gives
\begin{align*}
 \limsup_{\eta\downarrow0}\bigl(\mathcal J_\eta(q)-\mathcal J_\eta(p)\bigr)
 &\le \int_q^p\frac{\pi}{2v^2}\int_{1/2}^{3/2}
 \left(2.47-\tfrac2{25}\one_{\{t\ge1\}}\right)t(-\cos\pi t)\dd t\dd v\\
 &\le 2.43(1/q-1/p)<0.001035 .
\end{align*}
Indeed the unrestricted normalized mass is at most \(\e^X\), which
justifies dominated convergence in \(v\). The integral of
\(t(-\cos\pi t)\) over the full range is \(2/\pi\), of which
\([1,3/2]\) contributes at least \(1/\pi\).

With only \(\phi\) changed to \(p\), the forward and reverse
calculations give upper bounds \(-0.001040983171\) and
\(-0.001040989812\) for \(\lim_{\eta\downarrow0}\mathcal J_\eta(p)\).
Either bound proves the sign at \(q\) by the comparison above.
Direct integration at \(p\) gives the upper bound
\(-0.001094221432\), for which even the uniform estimate
\(B_\eta\le5/2\) suffices, since
\[
 -0.001094221432+\tfrac52(1/q-1/p)\le-0.000030196950.
\]

\section{The exact threshold for the polynomial test}\label{diag}
We now drop the sparse-gap assumption of Section~\ref{one} and
examine the diagonal without the restrictions \eqref{rules}.
No hypothesis on the zeros is needed in this section.

Fix \(0<\phi<1\), write \(a=\pi\phi\), and take \(0<\eta<X<1\).
Let \(\ord_{\eta,X}\) consist of the empty vector and all vectors
\(\mathbf u=(u_1,\ldots,u_k)\) with
\[
 u_1>\cdots>u_k>\eta,\qquad x=\sum_{j=1}^k u_j<X .
\]
Give the empty vector mass one and use
\(\dd\omega=\prod_{j=1}^k\dd u_j/u_j\) on the other components.
The measure is finite. For \(J\subseteq [k]=\{1,\ldots,k\}\), let
\(\mathbf u_J\) be the corresponding subvector in the same order.

For a complex weight \(b\in L^2(\dd\omega)\) define the entire function
\begin{equation}\label{E}
 E_b(s)=\e^{i\phi s}\int_{\ord_{\eta,X}}\overline{b(\mathbf u)}
  \sum_{J\subseteq[k]} b(\mathbf u_J)
  \prod_{j\notin J}\frac{s}{\pi}\bigl(\e^{2iau_j}-1\bigr)\dd\omega.
\end{equation}
For \(P(z)=\sum_m c_mz^m\) put
\[
 D_b(P)=\sum_m c_m E_b^{(m)}(0).
\]
The dependence on \(\phi,\eta,X\) is implicit. Call a polynomial \(P\) admissible if
\begin{equation}\label{lines}
 \im P(v)\ge0,\qquad \im P(v+i)\ge0\qquad(v\in\R).
\end{equation}
The two lines correspond to a window containing zero or one ordinate.

For the real weights used in Section~\ref{res}, extended by zero
outside \(\cA_{\eta,X}\), this agrees with \eqref{gen}. Indeed,
\[
 \e^{ia(x-x_J)}
 \prod_{j\notin J}\left(\frac{2is}{\pi}\sin(au_j)\right)
   =\prod_{j\notin J}\frac{s}{\pi}\bigl(\e^{2iau_j}-1\bigr).
\]
The conjugate in \eqref{E} comes from the full vector on the
\(\overline R\) side. We now allow arbitrary complex weights on
\(\ord_{\eta,X}\).

\begin{theorem}\label{threshold}
Fix \(0<X<1\) and \(0<\phi<1\). The following are equivalent.
\begin{enumerate}
\item There exist \(0<\eta<X\), a weight \(b\in L^2(\dd\omega)\) and an
admissible polynomial \(P\) with \(\im D_b(P)<0\).
\item \(\phi>1/(1+X)\).
\end{enumerate}
When the inequality holds, one can take \(b(\varnothing)=1\) and
use smooth weights supported on finitely many ordered boxes on the
nonempty components.

If \(0<\phi<1/(1+X)\), put
\[
 h=\min\{\phi(1-X),\,1-\phi(1+X)\}.
\]
For every \(0<\eta<X\), every \(b\in L^2(\dd\omega)\) and every
admissible polynomial \(P\) of degree \(m\ge1\) with leading
coefficient \(c_m\), we have
\[
 \im D_b(P)\ \ge\ |c_m|h^m\|b\|_2^2.
\]
\end{theorem}

Only the implication (2)~\(\Rightarrow\)~(1) is needed to prove
Theorem~\ref{short}. We establish it below. Section~\ref{grid}
proves the converse, including equality at the threshold, and
the quantitative assertion. At equality, Proposition~\ref{degreebar}
gives strict positivity for every nonzero weight and each fixed
nonconstant admissible polynomial. At \(\phi=1/(1+X)+\delta\),
Proposition~\ref{prop:degree}
shows that the least degree in (1) is of order \(\log(1/\delta)\)
as \(\delta\downarrow0\), with constants depending only on \(X\).

\subsection{Approximation and the sign of the diagonal}\label{signsec}
Write \(\ord_k\) for the component of \(\ord_{\eta,X}\) with \(k\)
coordinates. Integrating out the deleted coordinates gives
\[
 \int_{\ord_k}|b(\mathbf u_J)|^2\dd\omega(\mathbf u)
 \le \bigl(\log(X/\eta)\bigr)^{k-|J|}\|b\|_2^2 .
\]
In particular the lifted functions are well defined up to null sets.
Since \(k<X/\eta\), the integral in \eqref{E} is a polynomial in \(s\)
before multiplication by \(\e^{i\phi s}\). Cauchy--Schwarz, applied
to the difference of the two quadratic forms, gives
\[
 |D_b(P)-D_c(P)|\ll_{\eta,X,\phi,P}
       (\|b\|_2+\|c\|_2)\|b-c\|_2.
\]
The same bound holds for \(E_b(s)-E_c(s)\) with \(s\) fixed.
On each nonempty component, finite sums of products \(\prod b_j(u_j)\)
with smooth factors supported on disjoint, strictly ordered intervals
and with the closed box inside the simplex are dense in \(L^2\).
Indeed, one can approximate by small rectangles away from the
boundary and smooth the factors. The value at the atom is specified
separately.

For \(b=1\) the inner sum in \eqref{E} at \(s=\pi\) is
\(\e^{2iax}\). Using \(C_\eta\) and \(M_\eta\) from Section~\ref{loss},
we obtain from \eqref{base}
\begin{equation}\label{fullsign}
 \lim_{\eta\downarrow0}\frac{\im E_1(\pi)}{C_\eta}
 =\int_0^X \sin(a(1+2x))\dd x
 =\frac{\sin(aX)\sin(a(1+X))}{a}.
\end{equation}
Here \(0<\phi X<1\) and \(0<\phi(1+X)<2\). If \(\phi>1/(1+X)\),
the limit is strictly negative. Fix \(\eta>0\) small enough that
\(\im E_1(\pi)<0\), then choose \(0<r<\pi\) sufficiently close
to \(\pi\) that \(\im E_1(r)<0\).

Recall the polynomials \(P_{m,r}\) from Section~\ref{test}. They
satisfy \eqref{lines} by \eqref{poly}. For every fixed \(b\),
the same Taylor expansion gives
\begin{equation}\label{taylorrep}
 \lim_{m\to\infty} D_b(P_{m,r})
       =\frac{E_b(r)-E_b(0)}{\sin r},\qquad
       E_b(0)=\|b\|_2^2 .
\end{equation}
The quotient is analytic for \(|r|<\pi\) after removal of the
singularity at zero. Taking \(b=1\) and then a sufficiently large \(m\)
gives \(\im D_1(P_{m,r})<0\). Approximation by smooth box weights,
keeping the mass at the empty vector equal to one, preserves this
strict inequality. This proves (2)~\(\Rightarrow\)~(1) in
Theorem~\ref{threshold}.

At \(\phi=1/2\) the right side of \eqref{fullsign} is
\(\sin(\pi X)/\pi>0\). Section~\ref{grid} will show why complex
weights and other polynomials cannot yield the opposite sign.

\subsection{A sharp test with a prescribed cutoff}
The existential quantifier on \(\eta\) in Theorem~\ref{threshold}
is essential. For a cutoff leaving at most one coordinate we can
determine the sign explicitly.

\begin{prop}\label{onelevel}
Suppose \(X/2\le\eta<X\). Put
\[
 f(u)=\e^{2iau}-1,\qquad J=\int_\eta^X\sin^2(au)\,\frac{\dd u}{u}.
\]
Then
\[
 \min_{\|b\|_2=1}\im E_b(\pi)=\sin a-\sqrt J.
\]
There exist a weight \(b\) and an admissible polynomial \(P\) with
\(\im D_b(P)<0\) if and only if \(J>\sin^2 a\).
\end{prop}

\begin{proof}
Since the sum of the coordinates is strictly less than \(X\),
only the atom and the one-dimensional component occur.
Write \(b_0=b(\varnothing)\) and \(b_1(u)=b((u))\). We have
\(\|f\|_2=2\sqrt J\) for the measure \(\dd u/u\), and
\[
 E_b(\pi)=\e^{ia}\bigl(\|b\|_2^2+b_0\ip{b_1}f\bigr).
\]
The cross term has modulus at most
\(2\sqrt J|b_0|\|b_1\|_2\le\sqrt J\|b\|_2^2\).
Taking \(b_0=1/\sqrt2\) and \(b_1=i\e^{ia}f/(\sqrt2\|f\|_2)\)
attains the minimum. When this is negative, continuity followed by
\eqref{taylorrep} gives a test with \(r<\pi\) and finite \(m\).

For the converse, \eqref{E} gives
\[
 D_b(P)=\|b\|_2^2P(i\phi)+
 \frac{b_0 P'(i\phi)}{\pi}
 \int_\eta^X\overline{b_1(u)}(\e^{2iau}-1)\frac{\dd u}{u}.
\]
For an admissible \(P\) the imaginary part is nonnegative throughout
\(0<\im z<1\). Indeed, on writing \(z=x+iy\), add
\(\eps\cosh x\cos(y-1/2)\) to \(\im P(z)\). The resulting harmonic
function is nonnegative on the boundary of every sufficiently wide
rectangle \([-R,R]\times[0,1]\), since the added term dominates
polynomial growth on the vertical sides. Apply the minimum principle
and let \(R\to\infty\), then \(\eps\downarrow0\).

If \(P\) is nonconstant, the strong minimum principle gives strict
positivity in the open strip. Apply Schwarz--Pick in the upper
half-plane to \(w\mapsto P((\log w)/\pi)\) at \(w=\e^{i\pi\phi}\),
using \(0<\arg w<\pi\). It follows that
\[
 |P'(i\phi)|\le\frac{\pi}{\sin(\pi\phi)}\,\im P(i\phi),
\]
which also holds for constants. By Cauchy--Schwarz and
\(2|b_0|\|b_1\|_2\le\|b\|_2^2\),
\[
 \im D_b(P)\ \ge\
 \left(1-\frac{\sqrt J}{\sin(\pi\phi)}\right)
 \|b\|_2^2\im P(i\phi).
\]
This is nonnegative for \(J\le\sin^2 a\), including equality.
\end{proof}

For example, \(X=1/2,\ \phi=3/4,\ \eta=9/20\) give \(\phi>2/3\)
and \(J\le\log(10/9)<1/2=\sin^2(3\pi/4)\). Thus a negative
test exists for some cutoff by Theorem~\ref{threshold}, whereas
this particular cutoff excludes it. Proposition~\ref{opcrit}
gives a criterion with any number of coordinates.

\section{Small gaps in short intervals under RH}\label{momsec}
In this section assume RH. Let \(L=\log T\), \(H=T^\theta\) with
\(0<\theta\le1\) fixed, and keep \(0<\phi<1\), \(a=\pi\phi\).
We denote the Hilbert transform by \(\mathcal H\) to distinguish it
from the interval length \(H\). As in Section~\ref{one}, write
\(D_0=L/(2\pi)\) and \(v(n)=\log n/L\).
All local \(L^p\) norms use \(\dd t/H\). Write \(I=[T,T+H]\),
\(I^*=[T-H/4,T+5H/4]\) and \(I^{**}=[T-H/2,T+3H/2]\).
For \(f=\one_{(-\phi/2,\phi/2)}\), put
\[
 F(t)=\sum_\gamma f(D_0(\gamma-t)),
\]
summing over ordinates of both signs. For any fixed real even Schwartz
function \(g\) with smooth compactly supported transform, the explicit
formula \cite[Lemma 1]{GG} gives, uniformly on \(I^{**}\),
\begin{equation}\label{explicit}
 \sum_\gamma g(D_0(\gamma-t))=\widehat g(0)
 -\frac1L\sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n}\widehat g(v(n))
             (n^{-it}+n^{it})+O_g(L^{-1}).
\end{equation}
Indeed, \(g(D_0(z-t))\) has transform
\(D_0^{-1}\e^{-2\pi it\xi}\widehat g(\xi/D_0)\).
Since \(T/2\le t\le5T/2\), Stirling's formula gives the main term
\(\widehat g(0)\log(t/(2\pi))/L=\widehat g(0)+O_g(L^{-1})\).
If \(\supp\widehat g\subset[-K,K]\), integration by parts in the
Fourier integral gives, for every positive integer \(A\),
\[
 |g(D_0(\pm i/2-t))|
 \ll_{g,A}\e^{\pi K D_0}(1+D_0t)^{-A}
 \ll_{g,A} T^{K/2}(TL)^{-A}.
\]
Thus the polar terms are negligible for each fixed support.

\subsection{Local moments and smoothing}
For each fixed integer \(k\ge1\) choose \(\delta>0\) with \(k\delta<\theta\).
Majorize \(f\) by a nonnegative \(g\) as above with
\(\supp\widehat g\subset[-\delta,\delta]\). A sufficiently dilated
and rescaled square of a real even band-limited Schwartz function
nonzero at the origin suffices. The higher prime powers in
\eqref{explicit} are bounded absolutely, since
\(L^{-1}\sum_{p\le T^{\delta/2}}\log p/p\ll_\delta1\)
and the terms of exponent at least three converge absolutely.
The prime coefficients satisfy
\[
 \sum_{p\le T^\delta}
 \frac{(\log p)^2}{pL^2}|\widehat g(v(p))|^2\ll_g1.
\]
In fact, if \(A(t)=\sum_p a_p p^{-it}\) is the corresponding
prime polynomial and \(A(t)^k=\sum_n c_n n^{-it}\), then
\[
 \sum_n |c_n|^2\le k!\left(\sum_p |a_p|^2\right)^k\ll_{k,g}1,
\]
since each product of \(k\) primes has at most \(k!\) orderings.
The polynomial \(A^k\) has length at most \(T^{k\delta}\). Translating
the interval only multiplies its coefficients by phases. As
\(|I^{**}|=2H\), the mean value theorem \eqref{MVbound} gives
\[
 \frac1H\int_{I^{**}}|A(t)|^{2k}\dd t
 \ll (1+T^{k\delta}/H)\sum_n |c_n|^2\ll_{k,g}1 .
\]
Taking \(2k\ge p\) and choosing the majorant separately for each \(k\)
proves
\begin{equation}\label{count}
 \|F\|_{p,I^{**}}\ll_{p,\theta,\phi}1\qquad(1\le p<\infty).
\end{equation}

\smallskip\noindent
For a real even \(\psi\in C_c^\infty(\R)\) let \(\widehat g=\widehat f\psi\)
and \(F_\psi(t)=\sum_\gamma g(D_0(\gamma-t))\). Then
\[
 F_\psi(t)=\int_\R \check\psi(u)F(t+u/D_0)\dd u,\qquad
 Q_\psi(t)=i\phi\psi(0)-\frac{2i}{\pi}
 \sum_{n\ge2}\frac{\Lambda(n)\sin(av(n))}{\sqrt n\log n}\psi(v(n))n^{-it}.
\]
By \eqref{explicit}, \(\im Q_\psi=F_\psi+O_\psi(L^{-1})\).
For \(|u|\le D_0H/4\), the translate \(I^*+u/D_0\) lies in \(I^{**}\).
For larger \(|u|\), use \(F(t+u/D_0)\ll\log(2+T+|u|)\) and rapid
decay of \(\check\psi\). Minkowski's inequality and \eqref{count} give
\[
 \|F_\psi\|_{p,I^*}\ll_{p,\theta,\phi}\|\check\psi\|_1+o_\psi(1).
\]

Choose a real smooth \(\chi\) supported in \((-1/4,5/4)\), equal to
one on \([0,1]\), and set \(\chi_H(t)=\chi((t-T)/H)\).
The multiplier of \(\mathcal H+i\) is \(2i\) on the negative half-line
and zero on the positive half-line. For \(\nu_n=\log n/(2\pi)\),
\[
 \int_0^\infty\left|\widehat{\chi_H n^{-it}}(\xi)\right|\dd\xi
 =\int_{H\nu_n}^\infty|\widehat\chi(v)|\dd v
 \ll_{\chi,A}(H\log n)^{-A}.
\]
The positive wave satisfies the analogous bound on the negative
half-line. If \(\supp\psi\subset[-K,K]\), the nonconstant coefficients
of \(Q_\psi\) have absolute sum \(O_\psi(T^{K/2})\), by
\(\Lambda(n)/\log n\le1\). Subtracting the constant before localizing,
we obtain uniformly on \(I\)
\[
 Q_\psi=i\phi\psi(0)+(\mathcal H+i)
       \{\chi_H(\im Q_\psi-\phi\psi(0))\}
       +O_{\psi,\chi,A}(T^{K/2-A\theta}).
\]
Choose \(A>K/(2\theta)\). Applying the \(L^p\) bound for
\(\mathcal H\) with the same measure \(\dd t/H\) on the full line
gives
\begin{equation}\label{allp}
 \limsup_{T\to\infty}\|Q_\psi\|_{p,I}
   \ll_{p,\theta,\phi}|\psi(0)|+\|\check\psi\|_1\qquad(1<p<\infty).
\end{equation}
For complex even \(\psi\), apply this norm estimate separately to
its real and imaginary parts. Evenness gives
\((\Re\psi)^\vee=\Re\check\psi\) and
\((\im\psi)^\vee=\im\check\psi\), so \eqref{allp} still holds.

Fix a real even \(\Psi\in C_c^\infty(\R)\) equal to one on
\([-1,1]\) and supported in \([-K,K]\). For \(B\ge1\) put
\(\psi_B(u)=\Psi(u/B)\) and \(Q_B=Q_{\psi_B}\).
As \(\check\psi_B(u)=B\check\Psi(Bu)\), \eqref{allp} implies
\[
 \sup_{B\ge1}\limsup_{T\to\infty}\|Q_B\|_{p,I}<\infty
 \qquad(1<p<\infty).
\]
Throughout, \(B\) is fixed when taking the limit in \(T\).
We also have
\begin{equation}\label{approx}
 \limsup_{T\to\infty}\|\im Q_B-F\|_{1,I}\ll B^{-1}.
\end{equation}
For \(|u|\le D_0 H/4\), translation by \(u/D_0\) changes each window
indicator on a set of measure at most \(2|u|/D_0\), and there are
\(O(HL)\) relevant ordinates by the Riemann--von Mangoldt formula.
Thus
\[
 \frac1H\int_I |F(t+u/D_0)-F(t)|\dd t\ll |u|.
\]
Since \(\int\check\psi_B=1\), integrating against
\(B|\check\Psi(Bu)|\) gives \eqref{approx}. The tail is
\(o_B(1)\) for fixed \(B\), as in the bound for \(F_\psi\).

\subsection{Transfer on the shorter interval}\label{transsec}
For a finite sum of smooth box weights as in Theorem~\ref{threshold}, take
\[
 R_b(t)=\sum_{n\ {\rm squarefree}}\mu(n)b(\mathbf u(n))
       \e^{-iav(n)}n^{-1/2-it},
\]
where \(\mathbf u(n)\) lists the \(v(p)\) for \(p\mid n\) in decreasing
order, and \(b\) is zero off \(\ord_{\eta,X}\). Each box gives a
product of prime sums, up to sign. For each factor use \eqref{allp}
with the even extension of
\(\psi(u)=b_j(u)\e^{-iau}/\sin(au)\) on \(u>0\).
The support avoids zero, and \(0<au<\pi\) there. The prime terms
of \(Q_\psi\) give \(-2i/\pi\) times the desired factor, and the
prime squares contribute
\(O_{b,\phi}(\sum_{T^{\eta/2}<p<T}1/p)=O_{b,\phi,\eta}(1)\).
The higher powers converge absolutely. H\"older's inequality now gives
\begin{equation}\label{Rm}
 \|R_b\|_{p,I}\ll_{p,b,\theta,\phi,\eta}1\qquad(1<p<\infty).
\end{equation}

Choose \(w\ge0\) smooth, supported compactly in \((0,1)\), with integral
one. For \(X<\theta\), fixed \(P\) and fixed \(B\ge1\), we claim
\begin{equation}\label{RHtrans}
 \lim_{T\to\infty}\frac1H\int_I w((t-T)/H)|R_b(t)|^2P(Q_B(t))\dd t
   =D_b(P).
\end{equation}
Let \(m=\deg P\). In the product \(R_bP(Q_B)\overline{R_b}\)
write \(n\) for the index from the first two factors and \(n'\)
for the one from \(\overline{R_b}\). Since \(n'\le T^X\), for every
\(n\ne n'\) we have
\[
 |\log(n/n')|\ge\log(1+1/n')\ge(2n')^{-1}.
\]
The Fourier transform of \(w\) thus contributes
\(O_{A,w}(T^{-A(\theta-X)})\) to each off-diagonal term.
The sums of absolute coefficients of \(R_b\) and \(Q_B\) are
\(O_b(T^{X/2})\) and \(O_\Psi(T^{KB/2})\), respectively.
Consequently the total off-diagonal contribution is
\[
 \ll_{A,b,P,\Psi,w,B}T^{X+mKB/2-A(\theta-X)}=o(1)
 \quad\text{for}\quad
 A>\frac{X+mKB/2}{\theta-X}.
\]
It suffices that the conjugate index be at most \(HT^{-\eps}\)
for a fixed \(\eps>0\). In particular \(X<\theta\) is the only
length restriction. The choice of \(A\) depends on \(B\) and
\(m\), both held fixed as \(T\to\infty\).

On the diagonal the index from \(R_b\) divides the squarefree \(n'\).
It selects a subset \(J\) of its prime factors. Each remaining prime
must come from a nonconstant term of \(Q_B\), where \(\psi_B=1\)
because \(v(p)<X<1\). To evaluate all fixed powers, use the formal
series \(\exp(sQ_B)\). The orderings cancel the factorial. At each
added prime the M\"obius sign and phase give
\[
 (-1)\e^{iau}\left(-\frac{2is}{\pi}\sin(au)\right)
      =\frac{s}{\pi}\bigl(\e^{2iau}-1\bigr).
\]
The factor \(1/n'\) gives the product measure in \eqref{E} by Mertens'
formula on fixed prime intervals. Coincidences contribute
\(O_{\eta,X,b,P}(\sum_{p>T^\eta}p^{-2})=o(1)\).
This proves \eqref{RHtrans} coefficient by coefficient.

\subsection{Proof of Theorem~\ref{short}}
Choose
\[
 \frac{1}{1+\theta}<\phi<\min(1,\lambda),
 \qquad \frac1\phi-1<X<\theta .
\]
By Section~\ref{signsec}, we can fix \(0<\eta<X\), a smooth box
weight \(b\) (a finite sum of products, with its value at the atom)
and an admissible polynomial \(P\) such that
\(\kappa=-\im D_b(P)>0\). In particular \(m=\deg P\ge1\).

Let \(G_T\) count consecutive pairs internal to \(I\) with gap
less than \(2\pi\phi/L\). Write \(w_H(t)=w((t-T)/H)\).
Take \(\tau>0\) with \(\supp w\subset[\tau,1-\tau]\).
Since \(\tau H>\pi\phi/L\) for large \(T\), every counting window
centred on \(\supp w_H\) lies inside \(I\). Each window containing
at least two ordinates contains an internal consecutive pair, counted
with multiplicity. Each such pair accounts for at most \(2\pi\phi/L\)
in measure. Hence
\[
 E=\{t\in\supp w_H:F(t)\ge2\},\qquad
 \frac{\meas(E)}H\le\frac{2\pi\phi G_T}{HL}.
\]

Put \(Z_B=\Re Q_B+iF\) and \(U_B=1+|Q_B|+F\).
By \eqref{lines}, \(\im P(Z_B)\ge0\) on \(\supp w_H\setminus E\).
Since \(|P(Z_B)|\ll_P U_B^m\) and
\(|P(Q_B)-P(Z_B)|\ll_P|\im Q_B-F|U_B^m\), Cauchy--Schwarz gives
\[
 \im\frac1H\int_I w_H|R_b|^2P(Q_B)\dd t
 \ge -C_{P,w}\big\||R_b|^2U_B^m\big\|_{2,I}
 \left(\sqrt{\frac{\meas(E)}H}+\|\im Q_B-F\|_{2,I}\right).
\]
The required bounds follow from
\[
 \begin{aligned}
 \big\||R_b|^2U_B^m\big\|_{2,I}
     &\le\|R_b\|_{8,I}^{2}\|U_B\|_{4m,I}^m,\\
 \|\im Q_B-F\|_{2,I}
     &\le\|\im Q_B-F\|_{1,I}^{1/3}
          \|\im Q_B-F\|_{4,I}^{2/3}.
 \end{aligned}
\]
By \eqref{count}--\eqref{Rm}, the upper limits as \(T\to\infty\)
of these right sides are \(O(1)\) and \(O(B^{-1/3})\), respectively,
with constants independent of \(B\).

Take a sequence realizing \(g_*=\liminf_{T\to\infty}G_T/(HL)\).
For each fixed \(B\ge1\), \eqref{RHtrans} along this sequence gives
\[
 \kappa\le C\bigl(\sqrt{2\pi\phi g_*}+B^{-1/3}\bigr).
\]
The constant \(C\) here uses the preceding bounds on the upper
limits, so it is independent of \(B\). We do not require a rate of
convergence in \eqref{RHtrans} uniform for growing \(B\).
Letting \(B\to\infty\) now yields \(g_*\ge\kappa^2/(2\pi\phi C^2)>0\).
All auxiliary choices can be made in terms of \(\theta,\lambda\).
Since \(\log\gamma_n/L=1+O(L^{-1})\) on \(I\), the slack
\(\phi<\lambda\) gives the normalization in the theorem.
\hfill\(\square\)

For \(\theta=1\), this also gives \(D(1/2+\eps)>0\) under RH.
Indeed, apply Theorem~\ref{short} on \([T/2,T]\) with
\(1/2<\lambda'<1/2+\eps\) and use
\(\lambda'/\log(T/2)<(1/2+\eps)/\log T\) for all large \(T\).

\section{A discrete model for the polynomial test}\label{grid}
We now prove the converse in Theorem~\ref{threshold} and derive
a quantitative obstruction at half the mean. The argument is
independent of RH. We use a rotated grid related to the half-lattice
model of Lagarias and Rodgers \cite{LR} and the alternative circular
unitary ensemble of Rodgers and Vallabhaneni \cite{RV}.

\subsection{A randomly rotated grid}
Let \(M\ge n\ge1\) be integers and choose a uniform angle \(\beta\)
in \([0,2\pi)\). Conditional on \(\beta\), assign to ordered
\(n\)-tuples of points on the grid \(\e^{i\beta}\{z:z^M=1\}\) the law
\[
 \mathbb P_\beta(z_1,\ldots,z_n)
    =\frac{|\Delta(z)|^2}{n!M^n},\qquad
 \Delta(z)=\prod_{j<k}(z_j-z_k).
\]
Repeated nodes have weight zero. Expanding the two Vandermonde
determinants and using orthogonality of the powers \(0,\ldots,n-1\)
on the grid gives total mass one. Write \(\E_G\) for expectation
including the rotation and \(\E_U\) for integration on \(\Torus^n\)
with density \(|\Delta|^2/n!\) relative to normalized product Haar
measure. The latter is the eigenvalue law of Haar measure on \(U(n)\).

Write \(p_k(z)=\sum_{j=1}^n z_j^k\). For an arc of length
\(0<\alpha<2\pi\), let \(q=\e^{i\alpha}\). For \(0<\rho<1\), set
\begin{align*}
 W_\rho(z)
   &=\frac{in\alpha}{2\pi}
     +\frac1\pi\sum_{j=1}^n
       \bigl(\log(1-\rho z_j)-\log(1-\rho qz_j)\bigr)\\
   &=\frac{in\alpha}{2\pi}+\frac1\pi\sum_{k\ge1}
       \frac{(q^k-1)\rho^k}{k}\,p_k(z),
\end{align*}
where the logarithms are defined by their power series.

\begin{lemma}\label{quadrature}
Suppose \(D+n-1<M\). For every analytic polynomial \(B\) of
total degree at most \(D\) in \(z_1,\ldots,z_n\) and every polynomial \(P\),
\[
 \E_G |B|^2P(W_\rho)=\E_U |B|^2P(W_\rho).
\]
If also \(\alpha\le 2\pi/M\) and \(P\) satisfies \eqref{lines}, then
\(\lim_{\rho\uparrow1}\im\E_G |B|^2P(W_\rho)\ge0\).
\end{lemma}
\begin{proof}
For fixed \(\rho<1\) the series converge absolutely. First average
over a common rotation on both sides. Every surviving monomial in
\(BP(W_\rho)\) has the same total degree as its partner in
\(\overline B\), hence at most \(D\). The factor \(|\Delta|^2\) is
rotation invariant. After multiplication by it, each individual
Laurent exponent has modulus at most \(D+n-1<M\). On this range
the grid average in each variable agrees with circle integration.
This proves the identity for every degree of \(P\).

For \(0<t<2\pi\), the argument of \(1-\e^{it}\) is \(t/2-\pi/2\).
Thus for almost every \(t\) in this interval,
\[
 \arg(1-\e^{it})-\arg(1-\e^{i(t+\alpha)})
   =-\alpha/2+\pi\one_{(2\pi-\alpha,\,2\pi)}(t).
\]
The constant part cancels \(n\alpha/(2\pi)\) in \(\im W_\rho\) in
the limit. Almost surely,
\[
 \lim_{\rho\uparrow1}\im W_\rho
 =\#\{j:\arg z_j\in(-\alpha,0)\pmod {2\pi}\}.
\]
If \(\alpha\le2\pi/M\), the open arc contains at most one grid point.
Its endpoints are hit with probability zero. For \(\rho\ge1/2\),
\[
 |1-\rho\e^{it}|^2=(1-\rho)^2+4\rho\sin^2(t/2)\ge2\sin^2(t/2).
\]
Together with \(|1-\rho\e^{it}|\le2\) and bounded arguments, this
gives a logarithmic majorant integrable to every finite power in the
common angle. For fixed \(n,M\) dominated convergence applies to
\(|B|^2P(W_\rho)\), so \eqref{lines} proves the second assertion.
\end{proof}

The common rotation is essential. A fixed grid can retain analytic
terms whose degrees differ from their conjugate partners by a nonzero
multiple of \(M\). The common rotation removes all such terms before
the grid average is evaluated.

\subsection{Translated polynomial moments}\label{match}
Changing the number of particles while keeping the arc fixed
translates the argument of the test polynomial. The range of
translations will give both a sign and a quantitative bound.

\begin{prop}\label{strip}
Suppose \(0<X<1\), \(0<\phi\le1/(1+X)\) and \(0<\eta<X\).
For every \(b\in L^2(\dd\omega)\) and every admissible polynomial \(P\),
\[
 \im D_b\bigl(P(\,\cdot+w)\bigr)\ge0
 \qquad\bigl(-\phi(1-X)\le\im w\le1-\phi(1+X)\bigr).
\]
\end{prop}
\begin{proof}
First take \(b\) to be a finite sum of smooth box weights with an
arbitrary value at the atom. Write \(w=v+it\), with \(v,t\) real.
For large integers \(N\) choose
\[
 D=\lfloor NX\rfloor,\quad M=\lfloor N/\phi\rfloor,\quad
 n=\lfloor N(1+t/\phi)\rfloor,\quad
 \alpha=2\pi\phi/N.
\]
The bounds on \(t\) give \(X\le1+t/\phi\le1/\phi-X\).
Thus \(1\le D\le n\), \(D+n\le M\) and \(\alpha\le2\pi/M\).
The bound \(D\le n\) allows us to use the trace formula below,
and the other two bounds give the hypotheses of Lemma~\ref{quadrature}.
Only the real translation \(P(\,\cdot+v)\) is used as the admissible
polynomial in that lemma.

Let \(\lambda=(k_1>\cdots>k_j)\) range over the strictly decreasing
integer vectors with \(k_j>\eta N\) and \(\sum k_i<XN\), together
with the empty vector. Define
\[
 B_N(z)=\sum_\lambda b(\lambda/N)\frac{p_\lambda(z)}{z_\lambda},
 \qquad p_\lambda=\prod_{k\in\lambda}p_k,\qquad
 z_\lambda=\prod_{k\in\lambda}k .
\]
Empty products are one and \(B_N\) has degree at most \(D\).
For arbitrary partitions \(\nu,\lambda\) of total sizes at most \(n\),
the unitary trace formula \cite[Theorem~2.1]{DE} states that
\[
 \E_U p_\nu\overline{p_\lambda}
 =\one_{\nu=\lambda}\prod_{k\ge1} k^{m_k(\lambda)}m_k(\lambda)!,
\]
where \(m_k\) counts parts equal to \(k\). This includes total size
\(n\). Indeed, in the Schur expansion of a power sum of this size,
every partition has at most \(n\) parts, so character orthogonality
applies without truncation.

To compute each moment use \(\exp(sW_\rho)\) as a formal power series.
After rotation only analytic degrees at most \(D\) contribute.
A term paired with \(p_\lambda\) from \(\overline{B_N}\) must supply
exactly its distinct parts. A subset \(\mu\subseteq\lambda\) comes
from \(B_N\) and the remaining parts come from the exponential.
The trace norm \(z_\lambda\) cancels the denominator on the conjugate
side. Writing \(h_k=(q^k-1)\rho^k/\pi\), the other factors are
\[
 \frac{1}{z_\mu}\prod_{k\in\lambda\setminus\mu}\frac{s h_k}{k}
 =\frac{1}{z_\lambda}\prod_{k\in\lambda\setminus\mu}s h_k ,
\]
since the orderings cancel the factorial. Taking \(\rho\uparrow1\)
at fixed \(N\), the generating function of the resulting moments is
\[
 E_{N,t}(s)=\e^{i\phi ns/N}\sum_{\lambda}
 \frac{\overline{b(\lambda/N)}}{z_\lambda}
 \sum_{\mu\subseteq\lambda} b(\mu/N)
 \prod_{k\in\lambda\setminus\mu}\frac{s}{\pi}(q^k-1).
\]
Here \(q=\e^{2ia/N}\) is independent of \(n\). The factor
\(1/k=N^{-1}/(k/N)\) gives the required measure, and \(k/N>\eta\)
bounds the number of parts uniformly. For every fixed derivative
at zero the sum converges by Riemann integration on the ordered
simplices. Since \(\phi n/N\to\phi+t\), we obtain coefficientwise
\[
 \e^{vs}E_{N,t}(s)\longrightarrow \e^{ws}E_b(s).
\]
Taking derivatives at zero corresponds to evaluating the translated
monomials. Lemma~\ref{quadrature} now gives
\[
 \im D_b\bigl(P(\,\cdot+w)\bigr)
 =\lim_{N\to\infty}\lim_{\rho\uparrow1}
   \im \E_G |B_N|^2P(W_\rho+v)\ge0 .
\]
For general \(L^2\) weights, approximate by smooth box weights
and use the continuity in Section~\ref{signsec} for the fixed
translated polynomial. This avoids evaluating an \(L^2\) equivalence
class at grid points.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{threshold}]
For \(\phi\le1/(1+X)\) the strip in Proposition~\ref{strip}
contains zero. Taking \(w=0\) rules out a negative sign, including
at equality. Together with Section~\ref{signsec} this proves the
equivalence.

Now suppose \(\phi<1/(1+X)\) and let \(h>0\) be as in the theorem.
The closed disc \(|w|\le h\) lies in the strip. If \(P\) has degree
\(m\ge1\) and leading coefficient \(c_m\), then
\[
 G(w)=D_b\bigl(P(\,\cdot+w)\bigr)
\]
is a polynomial of degree at most \(m\), with coefficient
\(c_mD_b(1)=c_m\|b\|_2^2\) at \(w^m\). Choose \(\beta\) such that
\(c_m\e^{im\beta}=-i|c_m|\). Averaging at \(m\) equally spaced
points cancels the powers of degrees \(1,\ldots,m-1\), so
\[
 0\le \frac1m\sum_{j=0}^{m-1}
    \im G\bigl(h\e^{i(\beta+2\pi j/m)}\bigr)
 =\im D_b(P)-|c_m|h^m\|b\|_2^2 .
\]
This proves the asserted lower bound.
\end{proof}

\smallskip\noindent
\emph{A matrix version.}
Let \(E_{c,b}\) be \eqref{E} with the outer factor
\(\overline{b(\mathbf u)}\) replaced by \(\overline{c(\mathbf u)}\).
Define \(D_{c,b}(P)\) by the derivative rule for \(D_b(P)\).
If a matrix polynomial \(P=(P_{ij})_{i,j\le l}\) satisfies
\((P(z)-P(z)^*)/(2i)\ge0\) on both lines, then under the hypotheses
of Proposition~\ref{strip}
\[
 \im\sum_{i,j=1}^l D_{b_i,b_j}\bigl(P_{ij}(\,\cdot+w)\bigr)\ge0
\]
for all \(b_1,\ldots,b_l\) and all \(w\) in the same closed strip.
Indeed, use a column \(B_N\) of grid polynomials in
\(B_N^*P(W_\rho+v)B_N\). The quadrature identity follows entrywise
by polarization, and the radial limit has nonnegative imaginary
part by the matrix hypothesis. The remaining limits are finite
sums of the scalar calculations. These inequalities constrain the
limiting diagonal, without imposing a lower bound on actual gaps.

\subsection{A quantitative obstruction at half the mean}\label{half}
For fixed \(X<1\), the value \(\phi=1/2\) lies strictly below
\(1/(1+X)\). We now bound the exponential generating function itself
at \(s=\pi\), before division by \(C_\eta\).

\begin{corollary}\label{halfcor}
If \(0<\eta<X<1\) and \(\phi=1/2\), then every
\(b\in L^2(\dd\omega)\) satisfies
\begin{equation}\label{strict}
 \im E_b(\pi)\ \ge\ \cos^2(\pi X/2)
 \max\bigl\{|b(\varnothing)|^2,\ \e^{-\pi X/2}\|b\|_2^2\bigr\}.
\end{equation}
\end{corollary}
\begin{proof}
Put \(h=(1-X)/2\) and \(\delta=\pi h\).
Apply Proposition~\ref{strip} to \(P_{m,r}\) from
Section~\ref{test} with \(w=\pm ih\). For fixed \(0<r<\pi\)
the Taylor argument of \eqref{taylorrep} gives
\[
 \lim_{m\to\infty}D_b\bigl(P_{m,r}(\,\cdot\pm ih)\bigr)
 =\frac{\e^{\pm ihr}E_b(r)-E_b(0)}{\sin r}.
\]
This limit is taken after the radial and grid limits in
Proposition~\ref{strip}. Since \(E_b(0)\) is real, multiplying by
\(\sin r>0\) and then letting \(r\uparrow\pi\) yields
\[
 \im\bigl(\e^{\pm i\delta}E_b(\pi)\bigr)\ge0 .
\]

Let \(F(c,b)\) denote \eqref{E} at \(s=\pi\) with the outer weight
replaced by \(\overline{c(\mathbf u)}\). Write \(F=K+iJ\) with
\(K,J\) Hermitian forms and \(J[b]=J(b,b)=\im E_b(\pi)\).
Both forms \(A_\pm=\cos\delta\,J\pm\sin\delta\,K\) are positive
semidefinite, and
\[
 F=\frac{\e^{i\delta}A_+-\e^{-i\delta}A_-}
          {2\sin\delta\cos\delta}.
\]
Cauchy--Schwarz for each form and then for the sum, using
\(A_++A_-=2\cos\delta\,J\), gives
\[
 |F(c,b)|\le
 \frac{\sum_\pm\sqrt{A_\pm[c]A_\pm[b]}}{2\sin\delta\cos\delta}
 \le \frac{\sqrt{J[c]J[b]}}{\sin\delta}.
\]
For \(c=\one_{\{\varnothing\}}\) we have \(F(c,b)=ib(\varnothing)\)
and \(J[c]=1\). This proves the first bound in \eqref{strict}.

For the second bound, take the inner product to be conjugate linear
in the first variable. With \(f(t)=\e^{i\pi t}-1\), define
\[
 (Ab)(\mathbf u)=\sum_{j=1}^k f(u_j)b(\mathbf u_{\widehat j}),
 \qquad (Ab)(\varnothing)=0,
\]
where \(\mathbf u_{\widehat j}\) is obtained by deleting coordinate \(j\).
Since \(|f(u_j)|\le\pi u_j\) and \(\sum_j u_j<X\), we have
\[
 |Ab(\mathbf u)|^2\le\pi^2 X\sum_j u_j|b(\mathbf u_{\widehat j})|^2.
\]
For a fixed remaining vector \(\mathbf v\) with sum \(x(\mathbf v)\),
a new coordinate \(t\) has a unique position in decreasing order
except at coincidences. The insertion intervals partition
\((\eta,X-x(\mathbf v))\) up to these null sets, and the factor
\(t\) cancels the denominator of \(\dd t/t\). Thus, with
\(y_+=\max(y,0)\),
\[
 \int\sum_j u_j|b(\mathbf u_{\widehat j})|^2\dd\omega(\mathbf u)
 =\int (X-x(\mathbf v)-\eta)_+|b(\mathbf v)|^2\dd\omega(\mathbf v)
 \le X\|b\|_2^2 .
\]
The right side includes the empty vector, of sum zero.
It follows that \(\|A\|\le\pi X\), uniformly in \(\eta\).

For the inverse exponential we use a sharper estimate of the
quadratic form. Write \(U=\int x|b(\mathbf u)|^2\dd\omega\).
Using \(|f(u_j)|\le\pi u_j\), apply Cauchy--Schwarz in the sum
and integral together, with weight \(u_j\). The insertion identity
above yields
\[
 \begin{aligned}
 |\ip b{Ab}|
 &\le\pi\left(\int\sum_j u_j |b(\mathbf u)|^2\dd\omega\right)^{1/2}
       \left(\int\sum_j u_j |b(\mathbf u_{\widehat j})|^2\dd\omega\right)^{1/2}\\
 &\le \pi\sqrt{U(X\|b\|_2^2-U)}
 \le \frac{\pi X}{2}\|b\|_2^2.
 \end{aligned}
\]
For \(v(t)=\e^{-tA}b\) this gives
\[
 \frac{\dd}{\dd t}\|v(t)\|_2^2=-2\Re\ip{v(t)}{Av(t)}
       \le\pi X\|v(t)\|_2^2,
 \qquad \|\e^{-A}\|\le\e^{\pi X/2}.
\]

For fixed \(\eta\) the number of coordinates is bounded, so \(A\)
is nilpotent. Each set of \(\ell\) deleted coordinates occurs in
\(A^\ell\) in exactly \(\ell!\) orders. Hence \(S_0=\exp A\) reproduces
the subset sum in \eqref{E}, and
\[
 F(c,b)=i\langle c,S_0b\rangle,\qquad
 J[b]=\Re\langle b,S_0b\rangle,\qquad
 \|S_0^{-1}\|=\|\exp(-A)\|\le\e^{\pi X/2}.
\]
Take \(c=(S_0^*)^{-1}b\). Then \(|F(c,b)|=\|b\|_2^2\) and
\(0\le J[c]=\Re\langle b,c\rangle\le\e^{\pi X/2}\|b\|_2^2\).
The estimate for \(F(c,b)\) gives
\[
 \sin^2\delta\,\|b\|_2^4\le J[c]J[b]
       \le\e^{\pi X/2}\|b\|_2^2 J[b].
\]
For \(b\ne0\), divide by \(\|b\|_2^2\) and use
\(\sin\delta=\cos(\pi X/2)\). The zero weight is immediate.
\end{proof}

In particular, the bound is strictly positive for every nonzero
weight, including those vanishing at the atom. Its coefficient of
\(\|b\|_2^2\) is independent of \(\eta\) and tends to zero as
\(X\uparrow1\).

\section{Positivity and the least degree near the threshold}\label{operator}

As \(\phi\) increases to \(\phi_*=(1+X)^{-1}\), the radius \(h\)
in Theorem~\ref{threshold} tends to zero. We prove strict positivity
at \(\phi_*\) for each nonconstant admissible polynomial, uniformly
over the cutoffs and weights of unit norm. We first give a
criterion valid on either side of the threshold.

\subsection{An operator criterion}
On \(L^2(\ord_{\eta,X},\dd\omega)\), with the inner product conjugate
linear in the first variable, put
\[
 (A_\phi b)(\mathbf u)=\sum_{j=1}^k(\e^{2\pi i\phi u_j}-1)
       b(\mathbf u_{\widehat j}),\qquad
 Z_\phi=i\phi I+A_\phi/\pi,\qquad S_\phi=\e^{\pi Z_\phi}.
\]
The empty sum is zero. Write \(A,Z,S\) for these operators at fixed
\(\phi\). The insertion estimate of Section~\ref{half} gives
\(\|A\|\le 2\pi\phi X\), and \(A\) is nilpotent since \(k<X/\eta\).
Each set of \(\ell\) deleted coordinates occurs in \(A^\ell\) in
\(\ell!\) orders. Thus \eqref{E} gives
\[
 E_b(s)=\ip b{\e^{sZ}b},\qquad D_b(P)=\ip b{P(Z)b}.
\]

\begin{prop}\label{opcrit}
Fix \(0<\eta<X<1\) and \(0<\phi<1\). Then \(\im D_b(P)\ge0\) for
every weight \(b\) and every admissible polynomial \(P\) if and only if
\(\im E_b(\pi)\ge0\) for every weight \(b\).
\end{prop}

\begin{proof}
Necessity follows from \eqref{taylorrep} by taking imaginary parts,
multiplying by \(\sin r\) and letting \(r\uparrow\pi\). Conversely,
suppose \(\im S=(S-S^*)/(2i)\ge0\). Put \(\xi=\e^{i\pi\phi}\) and
\[
 C=(S-\xi I)(S-\bar\xi I)^{-1},\qquad
 H(z)=P\left(\frac1\pi\operatorname{Log}
                  \frac{\xi-\bar\xi z}{1-z}\right)\quad (|z|<1).
\]
Since \(S=\xi\e^A\), the inverse exists and \(C\) is nilpotent. Also
\[
 \|(S-\bar\xi I)v\|^2-\|(S-\xi I)v\|^2
 =4(\im\xi)\ip v{(\im S)v}\ge0,
\]
so \(\|C\|\le1\). The fraction in \(H\) maps the disc onto the
upper half-plane. With the argument in \((0,\pi)\), the logarithm
divided by \(\pi\) takes values in the strip \(0<\im z<1\), where
\(\im P\ge0\) by the minimum principle used in Section~\ref{diag}.
Thus \(\im H\ge0\). The Taylor series of \(H\) terminates upon
substitution of \(C\) and gives \(H(C)=P(Z)\), since
\((\xi I-\bar\xi C)(I-C)^{-1}=S\) and
\(\operatorname{Log}(\xi\e^z)=i\pi\phi+z\) near zero.

For \(\|b\|_2=1\) the trigonometric polynomial
\[
 q_b(t)=1+2\Re\sum_{k\ge1}\e^{-ikt}\ip b{C^k b}
       =\Re\ip b{(I+\e^{-it}C)(I-\e^{-it}C)^{-1}b}
\]
has mean one. With \(v=(I-\e^{-it}C)^{-1}b\), it equals
\(\|v\|_2^2-\|Cv\|_2^2\ge0\).
For \(0<r<1\), integrating the series for \(H(r\e^{it})\) against
\(q_b(t)\dd t/(2\pi)\) gives \(\ip b{H(rC)b}\). Only finitely many
coefficients contribute, whence
\begin{equation}\label{opaverage}
 \im D_b(P)=\lim_{r\uparrow1}\int_0^{2\pi}
        \im H(r\e^{it})\,q_b(t)\,\frac{\dd t}{2\pi}\ge0 .
\end{equation}
Homogeneity gives the assertion for all \(b\). The equality in
\eqref{opaverage} uses only nilpotence. Positivity of \(\im S\)
is used to ensure \(q_b\ge0\).
\end{proof}

\subsection{Uniform positivity for a fixed polynomial}
\begin{prop}\label{degreebar}
Fix \(0<X<1\) and put \(\phi_*=(1+X)^{-1}\).
For each \(0<\phi\le\phi_*\) and each nonconstant admissible
polynomial \(P\) there is a \(c(P,\phi,X)>0\) such that
\[
 \im D_b(P)\ge c(P,\phi,X)\|b\|_2^2
 \qquad(0<\eta<X,\ b\in L^2(\dd\omega)).
\]
For every integer \(m\ge1\) there exists \(0<\eps(X,m)<1-\phi_*\) such that
\(\im D_b(P)\ge0\) for all cutoffs and weights whenever
\(\phi_*<\phi\le\phi_*+\eps(X,m)\) and \(P\) is admissible of degree
at most \(m\). Consequently the degrees of polynomials giving a
negative sign must tend to infinity as \(\phi\downarrow\phi_*\).
\end{prop}

\begin{proof}
For \(\phi\le\phi_*\), Theorem~\ref{threshold} and
Proposition~\ref{opcrit} give \(\im S\ge0\), so \eqref{opaverage}
holds for all unit vectors. A nonconstant \(P\) cannot be real on
both boundary lines. Indeed, reality on \(\R\) makes all its
coefficients real, and then the leading term of \(\im P(x+i)\)
is \(d c_d x^{d-1}\) for \(d=\deg P\). Thus \(\im P\) is positive
on an interval of one boundary line. The map inside \(P\) in the
definition of \(H\) takes the two open arcs between the zero and
pole of the fraction onto these lines. Hence on some closed subarc
of positive length, \(\im H(r\e^{it})\) has a positive lower bound
for all \(r\) sufficiently close to one.

We claim that the mass of this arc under \(q_b(t)\dd t/(2\pi)\)
is bounded below independently of \(b\) and \(\eta\).
For \(u_J=\prod_{j\in J}u_j\), Cauchy--Schwarz and
\(\sum_{|J|=\ell}u_J\le X^\ell/\ell!\) give
\[
 |(A^\ell b)(\mathbf u)|^2
 \le (\ell!)^2(2\pi\phi)^{2\ell}\frac{X^\ell}{\ell!}
      \sum_{|J|=\ell}u_J|b(\mathbf u_{[k]\setminus J})|^2 .
\]
On integration, \(u_J\) cancels the denominators of the inserted
coordinates. Each ordering of the two interlaced lists is counted
once, since the insertion positions are unique off the coincidence
sets. The inserted coordinates range over a subset of
\(t_1>\cdots>t_\ell>0\), \(\sum t_j<X\), of volume at most
\(X^\ell/(\ell!)^2\). It follows that
\[
 \|A^\ell\|\le\frac{(2\pi\phi X)^\ell}{\sqrt{\ell!}}.
\]
Write \(C=\tau(A)\), where
\(\tau(z)=\xi(\e^z-1)/(\xi\e^z-\bar\xi)\).
Choose \(\delta>0\) so that \(\tau\) is analytic on
\(|z|\le\delta\) and \(|\tau|\le r_0<1\) there. Cauchy's estimates
for the coefficients of \(\tau^k\) give
\[
 \|C^k\|\le r_0^k\sum_{\ell\ge0}
  \frac{(2\pi\phi X/\delta)^\ell}{\sqrt{\ell!}}\ll_{\phi,X}r_0^k .
\]
By diagonal extraction we can make each Fourier coefficient converge
along a subsequence of any sequence of the \(q_b\), even with varying
cutoffs. The geometric bound gives uniform convergence on the circle
and a real analytic limit. This limit is
nonnegative of mean one and cannot vanish on an arc. This proves
the claim and hence the first assertion by \eqref{opaverage}.

If the second assertion failed, take \(\phi_j\downarrow\phi_*\)
with negative tests \((\eta_j,b_j,P_j)\) of degree at most \(m\).
Normalize \(\|b_j\|_2=1\), subtract \(\Re P_j(0)\) from \(P_j\)
and divide by the Euclidean norm of the resulting coefficient vector.
These operations preserve the sign. Pass to a subsequence converging
coefficientwise to an admissible polynomial \(P\), which must equal
\(i\) if constant. The insertion estimate gives
\(\|A_\phi-A_\psi\|\le2\pi X|\phi-\psi|\) by
\(|\e^{2\pi i\phi u}-\e^{2\pi i\psi u}|\le2\pi u|\phi-\psi|\).
Thus on each space with cutoff \(\eta_j\),
\(\|P_j(Z_{\phi_j})-P(Z_{\phi_*})\|=o(1)\) by the uniform bound on
\(\|Z_\phi\|\). This contradicts the first assertion at \(\phi_*\),
which also holds with constant one for \(P=i\).
\end{proof}

\newpage
\subsection{The least degree of a negative test}

Fix \(0<X<1\) and put \(\phi_*=(1+X)^{-1}\). We write \(D_{b,\phi}\)
and \(E_{b,\phi}\) to display the dependence on the window length.
For \(0<\delta<1-\phi_*\) let \(m_X(\delta)\) be the least degree of an
admissible polynomial \(P\) such that
\[
 \im D_{b,\phi_*+\delta}(P)<0
 \qquad\text{for some }0<\eta<X,\quad
 b\in L^2(\ord_{\eta,X},\dd\omega),\quad \|b\|_2=1.
\]
Both the cutoff and the weight may depend on \(\delta\).

\begin{prop}\label{prop:degree}
Fix \(0<X<1\) and put \(L_\delta=\log(1/\delta)\). As \(\delta\downarrow0\),
\[
 L_\delta\ll_X m_X(\delta)
 \le \frac{L_\delta+\tfrac12\log L_\delta}{\log(1+\sqrt2)}+O_X(1).
\]
The upper bound holds with \(\eta=\delta\) and the constant
weight of unit norm on \(\ord_{\eta,X}\).
\end{prop}

\begin{proof}
\emph{Boundary integrals.}
For a unit vector \(b\) write \(q_\phi\) for the trigonometric polynomial
\(q_b\) above, formed using \(C=C_\phi\). The identity in \eqref{opaverage}
holds on either side of \(\phi_*\). Indeed, for each fixed \(\eta\) it
uses only the nilpotence of \(C_\phi\) and the Taylor series of \(H\).
For \(\phi>\phi_*\) the density \(q_\phi\) can take both signs.
Writing \(a=\pi\phi\) and \(\xi=\e^{ia}\), we parametrize the two
boundary arcs by
\[
 w=(-1)^l \e^{\pi x},\qquad
 \e^{it_{\phi,l}(x)}=\frac{w-\xi}{w-\bar\xi},\qquad
 x\in\R,\quad l=0,1.
\]
The inverse relation is \(w=\cos a-\sin a\cot(t/2)\). Thus the argument
of \(P\) tends to \(x+il\), and \(|dt|/(2\pi)=\rho_{\phi,l}(x)\dd x\) with
\[
 \rho_{\phi,l}(x)=
 \frac{\sin a}{2\cosh(\pi x)-2(-1)^l\cos a}.
\]
The radial limit may be taken under the integral for fixed \(P,\eta\).
In fact, \(|1-r\e^{it}|^2\ge 2\sin^2(t/2)\) for \(1/2\le r<1\).
Applied at the zero and the pole of the fractional linear map,
this bounds the integrand by a constant times one plus fixed powers
of two logarithmic singularities. Consequently, with
\(p_l(x)=\im P(x+il)\),
\begin{equation}\label{eq:degreeboundary}
 \im D_{b,\phi}(P)
 =\sum_{l=0}^1\int_{\R}p_l(x)Q_{\phi,l}(x)\dd x,
 \qquad Q_{\phi,l}(x)=q_\phi(t_{\phi,l}(x))\rho_{\phi,l}(x).
\end{equation}

\emph{Variation of the density.}
Let \(\phi=\phi_*+\delta\) with \(0\le\delta\le(1-\phi_*)/2\).
All estimates below are uniform in \(\eta\) and \(b\). On a sufficiently
small disc about zero the functions
\[
 \frac{\xi(\e^z-1)}{\xi \e^z-\bar\xi},\qquad
 \frac{1}{\xi \e^z-\bar\xi}
\]
are uniformly bounded, the first by some \(r_0<1\). Cauchy's estimates
and \(\|A_\phi^j\|\le(2\pi\phi X)^j/\sqrt{j!}\) therefore give
\[
 \|C_\phi^k\|\ll_X r_0^k,\qquad
 \|(S_\phi-\bar\xi I)^{-1}\|\ll_X 1 .
\]
Since \(\|A_\phi-A_{\phi_*}\|\le 2\pi X\delta\), the exponential
series and the difference formula for inverses give
\(\|C_\phi-C_{\phi_*}\|\ll_X\delta\). Telescoping the powers yields
\(\|C_\phi^k-C_{\phi_*}^k\|\ll_X k r_0^{k-1}\delta\) for \(k\ge1\).
Hence \(\|q_\phi\|_\infty+\|q'_\phi\|_\infty\ll_X1\) and
\(\|q_\phi-q_{\phi_*}\|_\infty\ll_X\delta\).
More precisely, writing out both halves of the Fourier series of
\(q_\phi\) gives a holomorphic extension to a common strip. For
any fixed \(d>0\) with \(r_0\e^d<1\),
\[
 \sup_{|\im z|\le d}|q_\phi(z)|
 \le 1+O_X\left(\sum_{k\ge1}(r_0\e^d)^k\right),\qquad
 \|q_\phi''\|_\infty\ll_X\sum_{k\ge1}k^2r_0^k\ll_X1.
\]
These bounds are uniform in the cutoff and the unit vector.

The angles also vary with \(\phi\). Since \(|w-\bar\xi|\gg_X 1+|w|\)
for real \(w\), the two circle points corresponding to the same \(x,l\)
are at distance \(O_X(\delta)\). Also
\(\rho_{\phi,l}(x)\asymp_X \e^{-\pi|x|}\) and
\(|\partial_\phi\rho_{\phi,l}(x)|\ll_X \e^{-\pi|x|}\). Thus
\begin{equation}\label{eq:degreeperturb}
 |Q_{\phi,l}(x)-Q_{\phi_*,l}(x)|\ll_X \delta \e^{-\pi|x|}.
\end{equation}

\emph{Lower bound for the degree.}
At \(\phi_*\) the functions \(q_{\phi_*}\) are nonnegative and have mean
one. The exponential decay of their Fourier coefficients makes their
closure in \(C^\infty\) compact, with every member real analytic.
We claim that for some integer \(N=N(X)\ge1\),
\[
 \meas\{t\in[0,2\pi):q_{\phi_*}(t)<s\}\ll_X s^{1/N}
 \qquad(0<s<1).
\]
Indeed, at each point some derivative of order \(j\ge0\) is nonzero,
since the mean is one. By continuity and compactness we may cover
the product of this closure and the circle by finitely many products
of neighbourhoods and arcs, on each of which \(|q^{(j)}|\ge c_X>0\)
for some \(j\le N\). If \(j\ge1\) and the sublevel set on such an arc
has length \(h>0\), choose \(j+1\) of its points with pairwise distances
\(\gg_j h\). The divided difference of order \(j\) at these points is
\(O_j(s/h^j)\), while the mean value theorem bounds its absolute value
below by \(c_X/j!\). The case \(j=0\) is immediate. Summing over the
arcs proves the claim.

A constant cannot give a negative test. For an admissible polynomial
of degree \(m\ge1\), normalize \(\max_{l=0,1,\ |x|\le m}p_l(x)=1\),
which is possible by the proof of Proposition~\ref{degreebar}.
Interpolating \(p_l\) at \(-m,-m+2,\ldots,m\) gives
\[
 \max_{|x|\le m}|p_l'(x)|\le\frac{m(2m)^{m-1}}{m!},\qquad
 |p_l(x)|\le (2\e|x|/m)^m\quad (|x|\ge m).
\]
Indeed, the Lagrange denominators have moduli \(2^m j!(m-j)!\)
for \(0\le j\le m\). It follows that
\(\sum_l\int_{\R}p_l(x)\e^{-\pi|x|}\dd x\le \e^{Cm}\)
for an absolute \(C\). Moreover, on one boundary line \(p_l\ge1/2\)
on an interval in \([-m,m]\) of length at least \(\e^{-Cm}\), after
increasing \(C\). Its image at \(\phi_*\) is an arc of length at least
\(\e^{-C_Xm}\) by the formula for \(\rho_{\phi_*,l}\). Taking
\(s=\e^{-C'_Xm}\) with \(C'_X\) sufficiently large, our sublevel estimate
gives \(q_{\phi_*}\ge s\) on at least half this arc. By
\eqref{eq:degreeboundary} and \eqref{eq:degreeperturb}, enlarging
\(C_X\) if necessary, we obtain
\[
 \im D_{b,\phi}(P)\ge \e^{-C_Xm}-\delta \e^{C_Xm}.
\]
A negative value therefore requires \(m\gg_X\log(1/\delta)\).

\emph{A finite cutoff.}
We record the first correction to the limiting measure of
Section~\ref{loss}. Set \(F(t)=M_1([0,t])\), so \(F(t)=1\) for
\(0\le t\le1\), including the mass at zero. Marking a coordinate
and deleting it identifies \(t\dd M_1(t)\) with the convolution
of \(\dd M_1\) and \(\one_{(1,\infty)}(t)\dd t\). Thus
\[
 tF'(t)=F(t-1),\qquad (t+1)G'(t)=G(t-1)-G(t)
 \quad(t>1),\qquad G(t)=\frac{F(t)}{t+1}.
\]
Integrating \(((t+1)G(t))'=G(t-1)\) over successive unit
intervals gives \(1/2\le G(t)\le1\). Write
\(L_n=\sup_{n<t<n+1}|G'(t)|\). Since \(G\) is locally absolutely
continuous, \(|G(t)-G(t-1)|\le\max(L_{n-1},L_n)\) for \(n<t<n+1\).
Consequently \(L_0=1\) and
\[
 L_n\le\frac{\max(L_{n-1},L_n)}{n+1},\qquad
 L_n\le\frac{1}{(n+1)!}\quad(n\ge1).
\]
It follows that \(G(t)\) tends to a constant \(c\in[1/2,1]\).
The remainder \(F(t)-c(t+1)\) decays faster than every inverse
power of \(t\), by summing the bounds on \(L_n\).

By scaling, \(M_\eta([0,x])=F(x/\eta)\). There is no atom at \(X>0\).
For \(f\in C^1[0,X]\), integration by parts now gives
\begin{align*}
 \int_{[0,X)}f(x)\dd M_\eta(x)
 &=f(X)F(X/\eta)-\int_0^X f'(x)F(x/\eta)\dd x\\
 &=\frac c\eta\left(\int_0^X f(x)\dd x+\eta f(0)
                        +O_X(\eta^2\|f\|_{C^1})\right).
\end{align*}
Indeed the integral of the absolute remainder on the \(x\)-scale
is \(O(\eta)\). This formula retains the contribution at the origin.

Take \(b=1/\|1\|_2\) on \(\ord_{\eta,X}\). Since
\((I+C_\phi)(I-C_\phi)^{-1}=(S_\phi-\cos a\,I)/(i\sin a)\),
we have \(q_\phi(0)=\im E_{b,\phi}(\pi)/\sin a\).
By the constant-weight identity of Section~\ref{signsec}, this is
the ratio of \(\int_{[0,X)}\sin(a(1+2x))\dd M_\eta(x)\) to
\(\sin a\, M_\eta([0,X))\). In \eqref{base} we have
\(I_{\phi_*}(X)=0\) and
\[
 \left.\frac{\partial}{\partial\phi}I_\phi(X)\right|_{\phi=\phi_*}
 =-(1+X)^2\sin(\pi\phi_*).
\]
Applying the expansion to the numerator and denominator yields
\[
 q_\phi(0)=\frac{\eta-(1+X)^2\delta}{X}
             +O_X\bigl((\eta+\delta)^2\bigr).
\]
In particular \(\eta=\delta\) gives
\(q_\phi(0)=-(2+X)\delta+O_X(\delta^2)\le-c_X\delta\)
for all sufficiently small \(\delta>0\).

\emph{Using both boundary lines.}
Put \(u=\pi x\). As \(u\to+\infty\) choose the arguments near zero.
The boundary parametrization gives
\begin{align*}
 t_{\phi,l}(x)&=-2(-1)^l\sin a\,\e^{-u}+O_X(\e^{-2u}),\\
 \rho_{\phi,l}(x)&=\sin a\,\e^{-u}\bigl(1+O_X(\e^{-u})\bigr).
\end{align*}
In the weighted mean of the two values of \(q_\phi\), the
first-order terms cancel. Taylor's theorem and the uniform bound
for \(q_\phi''\) give, for all \(x\in\R\),
\[
 \frac{\sum_{l=0}^1 q_\phi(t_{\phi,l}(x))\rho_{\phi,l}(x)}
      {\sum_{l=0}^1\rho_{\phi,l}(x)}
 \le -c_X\delta+C_X\min(1,\e^{-2u}),
\]
using boundedness of \(q_\phi\) away from the positive tail.

\emph{Choice of the boundary polynomial.}
Let \(P_n(y)\) be a real polynomial of degree \(n\), to be specified.
The real linear map \(R\mapsto\Re R(x+i/2)\) on real polynomials
of degree at most \(2n\) is triangular with diagonal entries one.
Choose \(R\) with image \(P_n(2x)^2\) and set \(P(z)=iR(z-i/2)\).
By conjugation \(p_0(x)=p_1(x)=P_n(2x)^2\), so \(P\) is admissible
of degree \(m=2n\).

Put \(y=2x\) and introduce the measures
\[
 \dd\mu_0(y)=\frac{\dd y}{\cosh(\pi y/2)},\qquad
 \dd\mu_1(y)=\frac{\e^{-\pi y/2}}{\cosh(\pi y)}\dd y .
\]
The densities are comparable, respectively, to \(\e^{-|u|}\)
and \(\e^{-|u|}\min(1,\e^{-2u})\), where \(u=\pi y/2\).
As \(\sum_l\rho_{\phi,l}(x)\asymp_X\e^{-|u|}\), the preceding
cancellation and \eqref{eq:degreeboundary} imply
\begin{equation}\label{eq:ratioMP}
 \frac{\im D_{b,\phi}(P)}
      {\int_{\R}P_n(2x)^2\sum_l\rho_{\phi,l}(x)\dd x}
 \le -c_X\delta+C_X
 \frac{\int_{\R}P_n(y)^2\dd\mu_1(y)}
      {\int_{\R}P_n(y)^2\dd\mu_0(y)} .
\end{equation}
The denominator on the left is strictly positive.

\emph{Two generating functions for the norms.}
Put \(\alpha=\sqrt2\), \(\Delta(z)=1-\alpha z+z^2\) and
\(\vartheta(z)=\arctan(z/(\alpha-z))\).
Define \(P_n\) by
\[
 \mathcal G(z,y)=
 \frac{\exp(2y\vartheta(z))}{\sqrt{\Delta(z)}}
 =\sum_{n\ge0}P_n(y)z^n ,
\]
taking the branches with \(\vartheta(0)=0\) and
\(\sqrt{\Delta(0)}=1\). This is the Meixner--Pollaczek generating
function with parameters \(1/2,\pi/4\) \cite[Eq.~18.23.7]{DLMF}.
Since \(\vartheta'(0)=1/\sqrt2\), the leading coefficient of
\(P_n\) is \((\sqrt2)^n/n!\).

Let \(K_j(z,w)=\int_{\R}\mathcal G(z,y)\mathcal G(w,y)\dd\mu_j(y)\)
for \(j=0,1\). Near \(z=w=0\) an integrable exponential majorant
permits extraction of coefficients under the integral. We claim that
\begin{equation}\label{eq:kernels}
 K_1(z,w)=\frac{\sqrt2}{1-zw},\qquad
 K_0(z,w)=\frac{2\sqrt{\Delta(z)\Delta(w)}}
 {(1-zw)(1-\sqrt2(z+w)+zw)} .
\end{equation}
Indeed, the substitution \(t=\e^{2\pi y}\) and the beta integral give
\[
 \int_{\R}\frac{\e^{sy}}{\cosh(\pi y)}\dd y=\frac{1}{\cos(s/2)}
 \qquad (|\Re s|<\pi).
\]
Thus, with \(\Theta=\vartheta(z)+\vartheta(w)\), multiplying
\(K_1,K_0\) by \(\sqrt{\Delta(z)\Delta(w)}\) gives
\(\sec(\Theta-\pi/4)\) and \(2\sec(2\Theta)\), respectively.
The addition formulas yield
\begin{align*}
 (\cos\Theta+\sin\Theta)\sqrt{\Delta(z)\Delta(w)}&=1-zw,\\
 (\cos\Theta-\sin\Theta)\sqrt{\Delta(z)\Delta(w)}&=1-\sqrt2(z+w)+zw.
\end{align*}
This proves \eqref{eq:kernels}. In particular
\(\int_{\R}P_n(y)^2\dd\mu_1(y)=\sqrt2\).

\emph{A lower bound for the second norm.}
Use \(1-\alpha(z+w)+zw=(1-\alpha z)(1-\alpha w)-zw\).
Expanding both denominators of \(K_0\) by geometric series and
taking the diagonal coefficient gives
\[
 \int_{\R}P_n(y)^2\dd\mu_0(y)=
 2\sum_{r=0}^n\sum_{k=0}^{n-r} b_{n-r,k}^2,\qquad
 b_{j,k}=[z^{j-k}]\frac{\sqrt{\Delta(z)}}{(1-\alpha z)^{k+1}} .
\]
All terms are real squares, so it suffices to keep \(r=0\).
Write \(A(t)=\alpha+\e^{it}\) and \(d_j=[z^j]\sqrt{\Delta(z)}\).
Summing first over \(k\) gives
\[
 \sum_{k=0}^n b_{n,k}\e^{ikt}
 =[z^n]\frac{\sqrt{\Delta(z)}}{1-A(t)z}
 =A(t)^n\sum_{j=0}^n d_j A(t)^{-j}.
\]
On \(|t|\le n^{-1/2}\) we have \(|1/A(t)|\le1/2\) for all
sufficiently large \(n\). The roots of \(\Delta\) lie on the unit
circle. Hence the Taylor series for \(\sqrt{\Delta}\) converges
uniformly on \(|z|\le1/2\) to a function bounded away from zero
there. The last finite sum is therefore bounded below in modulus
by a positive absolute constant. Moreover, on this arc,
\[
 |A(t)|^2=(1+\sqrt2)^2-2\sqrt2(1-\cos t)
          \ge(1+\sqrt2)^2-\sqrt2/n.
\]
By Parseval's identity,
\[
 \int_{\R}P_n(y)^2\dd\mu_0(y)\ge 2\sum_{k=0}^n b_{n,k}^2
 \gg n^{-1/2}(1+\sqrt2)^{2n}.
\]
The right side of \eqref{eq:ratioMP} is thus at most
\(-c_X\delta+C_X\sqrt m\,(1+\sqrt2)^{-m}\).
Choose the least even integer \(m\) exceeding
\[
 \frac{L_\delta+\tfrac12\log L_\delta}{\log(1+\sqrt2)}+C'_X .
\]
Since \(m\asymp L_\delta\) for sufficiently small \(\delta\),
the second term is \(O_X(\delta(1+\sqrt2)^{-C'_X})\).
Taking \(C'_X\) sufficiently large proves the upper bound.
\end{proof}

\newpage
\section{Two local versions of the gap estimate}\label{localext}
For an interval \(I\subset (0,\infty)\) put
\[
 G_\lambda(I)=\#\left\{n:\gamma_n,\gamma_{n+1}\in I,\quad
 (\gamma_{n+1}-\gamma_n)\frac{\log\gamma_n}{2\pi}<\lambda\right\}.
\]

\begin{theorem}\label{extensions}
Fix \(0<\theta\le1\). In both assertions the zeros are counted with multiplicity.
\begin{enumerate}
\item[(i)] Let \(A_0>0\) and \(\lambda>1/(1+\theta)\) be fixed. For every
sufficiently large \(T\) such that all zeros with ordinates in
\(I=[T,T+T^\theta]\) satisfy \(|\beta-1/2|\le A_0/\log T\), we have
\[
 G_\lambda(I)\gg_{A_0,\theta,\lambda} T^\theta\log T .
\]
\item[(ii)] Fix \(0<\eps<1\) and \(\lambda>1/(1+\min\{\theta,4/7\})\).
For every sufficiently large \(Y\), outside a set of \(t\in[Y,2Y]\)
of measure at most \(\eps Y\), we have unconditionally
\[
 G_\lambda([t,t+Y^\theta])\gg_{\eps,\theta,\lambda}Y^\theta\log Y .
\]
For \(7/10\le\theta\le1\) the same estimate holds with
\[
 \lambda=\frac{1.08375}{1+\theta}.
\]
In this case the implied constant depends only on \(\eps,\theta\).
\end{enumerate}
\end{theorem}

Part (i) places no restriction on zeros with ordinates outside \(I\).
For example, the last assertion of (ii) gives
\(\lambda=867/1520\) when \(\theta=9/10\), and implies the
bound \(0.543\) throughout \(721/724\le\theta\le1\).
In (ii) the lower bound is uniform over the retained starting points,
but its constant can depend on \(\eps\), which is fixed before \(Y\)
tends to infinity. We prove both parts by reducing a sequence of
intervals with few small gaps to the diagonal test of Section~\ref{test}.

\subsection{Local bounds for the zeros}
Write \(H=Y^\theta\), \(L=\log Y\), \(D_0=L/(2\pi)\), \(I=[t,t+H]\)
and \(J=[t+H/6,t+5H/6]\), where \(Y\le t\le 2Y\). Use the measure
\(\dd v/H\) for all norms and write \(F_1(v)\) for the number of
ordinates in \((v-\pi/L,v+\pi/L)\). Put \(\Delta_\rho=|\beta-1/2|\).
If either part fails, we can find a sequence with
\(G_\lambda(I)=o(HL)\) and
\begin{equation}\label{localinputs}
 \sum_{\gamma\in I}Y^{c\Delta_\rho}\ll HL,\qquad
 \|F_1\|_{p,J}\ll_p1\quad(1\le p<\infty).
\end{equation}
Here we may prescribe \(c=3\) in (i) and any fixed \(1<c<8/7\)
in (ii). We fix this exponent before choosing the sequence.
Constants may also depend on the fixed parameters.

In (ii), failure gives arbitrarily large \(Y\) for which more than
\(\eps Y\) starting points have \(G_\lambda(I)\le HL/j\), with
\(j\to\infty\). The first sum in \eqref{localinputs} over
\([Y,3Y]\) is \(O_c(YL)\) by \eqref{zd} with an exponent parameter
between \(c/2\) and \(4/7\), as in the proof of \eqref{bad}.
Fujii's bound in Section~\ref{one} gives
\(\int_Y^{3Y} F_1(v)^p\dd v\ll_p Y\) for each integer \(p\ge2\).
Each ordinate or integration point belongs to \(I\) for a set of
starting points of measure at most \(H\). Thus the averages over \(t\)
of the first sum divided by \(HL\) and of \(H^{-1}\int_I F_1^p\dd v\)
are bounded. Denote these quantities, in order, by \(A_\ell(t)\)
for \(\ell\ge1\). For each \(\ell\) take \(C_\ell>0\) bounding
its average for every \(Y\ge2\). Indeed, if the starting height for
a moment bound depends on \(\ell\), the unit interval bound for zeros
covers the remaining compact range after increasing \(C_\ell\).
By Tonelli's theorem, \(\sum_{\ell\ge1}2^{-\ell}A_\ell(t)/C_\ell\)
has average at most one. By Markov's inequality the set where
this sum exceeds \(2/\eps\) has
measure at most \(\eps Y/2\). We can therefore take a bad starting
point with sum at most \(2/\eps\). This gives all of
\eqref{localinputs} simultaneously.

For (i) take \(t=Y=T\) along a sequence violating the estimate.
The strip hypothesis and the Riemann--von Mangoldt formula give
the first bound. To prove the second, put
\[
 S_\delta(v)=\sum_{\gamma\in I}(1+\delta|D_0(\gamma-v)|)^{-4}.
\]
For fixed \(0<\delta\le1\) and \(1\le p<\infty\) we have
\begin{equation}\label{localshift}
 \|S_\delta\|_{p,J}\ll_p\delta^{-1}\|F_1\|_{p,J}+o_{\delta,p}(1).
\end{equation}
Indeed, cover the ordinates in \(I\) by windows centred at
\(v+j/(2D_0)\) with \(|j|\ll HL\), weighted by
\(O((1+\delta|j|)^{-4})\). The part of a translate outside \(J\)
costs \(O(L(|j|/(HL))^{1/p})\) in norm by the unit interval bound
for zeros. Its weighted sum tends to zero.

Take a nonnegative real even Schwartz function \(q\) with Fourier
support in \([-1,1]\) and \(q\ge1\) near zero, as in
Section~\ref{momsec}. For an integer \(k\) with \(2k\ge p\) choose \(\delta>0\) small
enough that \(k\delta<\theta\), \(\delta A_0\le1\) and
\(g(x)=q(\delta x)\ge1\) for \(|x|\le1/2\).
For \(x=D_0(\gamma-v)\) and \(y=D_0(\beta-1/2)\), Taylor's formula
and the rapid decay of \(q''\) in a fixed horizontal strip give
\[
 |\Re g(x-iy)-g(x)|\ll_q
 \delta^2 A_0^2(1+\delta |x|)^{-4}\qquad(\gamma\in I).
\]
The linear term has zero real part. On \(J\), the contribution from \(\gamma\notin I\)
to the explicit formula for any fixed test function of bandwidth \(b\)
is \(O_{g,N}(Y^{b/2}HL(HL)^{-N})=o(1)\) for sufficiently large \(N\),
by summing over unit intervals at distance \(\ge H/6\).
With \(b=\delta\), the prime side has bounded \(p\)-norm by the
argument for \eqref{count}, since the \(k\)-th power has length
at most \(Y^{k\delta}<H\). For large \(Y\), every ordinate counted by \(F_1(v)\) on \(J\)
lies in \(I\). Thus \(F_1(v)\le\sum_{\gamma\in I}g(D_0(\gamma-v))\),
and taking real parts in the explicit formula and applying
\eqref{localshift} gives
\[
 \|F_1\|_{p,J}\le C_{q,\delta,p,\theta}
       +C_{q,p}\delta A_0^2\|F_1\|_{p,J}+o_{\delta,p,A_0}(1).
\]
Choose \(\delta\) so that the coefficient of the norm is below
\(1/2\). This proves \eqref{localinputs} in (i).

\subsection{Transfer on the selected intervals}
Fix \(1/2<\phi<\min(1,\lambda)\). Since \(\log\gamma_n=L+O(1)\)
on \(I\), the number of internal gaps below \(2\pi\phi/L\) is
\(o(HL)\). Reflection gives \(o(HL)\) off-line zeros there, and
interpolation with \eqref{localinputs} gives
\[
 \sum_{\gamma\in I,\ \beta\ne1/2}Y^{c'\Delta_\rho}=o(HL)
 \qquad(0<c'<c).
\]
Write \(F\) for the count with window radius \(\pi\phi/L\).
Take nonnegative smooth \(w,\chi\) supported in \((1/6,5/6)\)
with \(\int w=1\), \(\supp w\subset(1/3,2/3)\) and
\(\chi=1\) on \([1/3,2/3]\). Set
\[
 W(v)=i\phi+(\mathcal H+i)\{\chi((\,\cdot-t)/H)(F-\phi)\}(v),
 \qquad
 \mathcal M U=\frac1H\int w((v-t)/H)U(v)\dd v .
\]
Here \(\mathcal H\) is the Hilbert transform. Since \(F\le F_1\),
\eqref{localinputs} bounds \(\|W-i\phi\|_{p,\R}\) for all fixed
\(1<p<\infty\). In the prime sums use \(v(n)=\log n/L\).
On \(J_0=[t+H/3,t+2H/3]\), \eqref{cellid} holds with
\(1<p<\infty,\ 0<b<1,\ pb<c\). Indeed, \eqref{localshift} at \(\delta=1\) bounds all
moments of the kernel sum in Lemma~\ref{cell}. Take \(r>p\) with
\(rb<c\) in its two H\"older estimates, and use the exterior bound
above. The commutator with the cutoff is \(O(H^{-1})\) within
distance \(H\) of \(I\) by the kernel's first absolute moment and
the unit interval bound. Farther away it decays rapidly. The error
from projecting the waves is \(O_A(Y^{b/2}H^{-A})\).

Let \(X<\theta\). Suppose that a fixed real box weight and each
of its smooth subdivisions give a bounded \(2+\delta\) moment of
\(R\) on \(J_0\) for some \(\delta>0\) depending on the subdivision.
Proposition~\ref{mom} applies with length \(H\). Indeed, choose
\(X+4h<B<1\) and \(X+(m+3)h<\theta\) in its proof.
Translation and dilation of the averaging weight give a truncation
error \(O_A(H^{-A})\) in \(L^1\) and \(L^\infty\). Every retained
band has upper endpoint below \(\theta\le1<c\), so \eqref{cellid}
applies for some \(p>1\). The retained product has length
\(\le Y^{X+(m+2)h}<H\), and \eqref{MVbound} uses \(H\) in the
denominator. Unequal indices satisfy
\(H|\log(n/n')|\gg Y^{\theta-X}\). In the replacement step, convergence in measure and the two
second moment bounds give convergence in \(L^q(J_0,\dd v/H)\)
for \(q=(2+\delta)/(1+\delta)<2\), as in Section~\ref{transfer}.
Pairing with \(\overline R\) gives \eqref{trans} with average
\(\mathcal M\) and the same diagonal. The exceptional set where \(F\ge2\) on the
support has measure \(o(H)\). The argument in Section~\ref{test} now gives
\(\im E_b(\pi)\ge0\) for each such weight. The diagonal is
\eqref{E} because the arithmetic calculation only uses the support
and factorization of the weight. Its continuity in \(L^2\) for fixed
\(\eta\) extends the conclusion to limits of these weights.

When \(X<c/2\), the moment condition holds on every box in
\(\ord_{\eta,X}\). Choose \(2X<r<c\). For each upper endpoint
\(v_j\), the multiplier argument in Lemma~\ref{Rbound} bounds the
corresponding prime sum in \(L^{r/v_j}\), since \(r<c\).
Their product has the required moment by
\(\sum_j v_j/r<X/r<1/2\). In (i), with \(c=3\), choose \(1/\lambda-1<X<\theta\)
with \(X>0\). In the first assertion of (ii) take
\(0<X<\min(\theta,4/7)\) with \(X>1/\lambda-1\) and prescribe
\(c>\max(1,2X)\) before selecting the intervals. In both cases
choose \(1/(1+X)<\phi<\min(1,\lambda)\). Approximation of the
constant weight now contradicts \eqref{fullsign}.

\subsection{The linear weight on dilated boxes}\label{dilation}
Write \(p=867/1600\), \(X_0=172/175\) and
\(\lambda=2p/(1+\theta)\). If \(\theta=1\), the last step of
the proof of Theorem~\ref{main} gives a fixed \(p'<p\) for which
the local bound holds on \([t,3t/2]\). This interval lies in
\([t,t+Y]\) for all \(Y\le t\le2Y\). The slack \(p'<p\)
absorbs the replacement of \(\log t\) by \(\log\gamma_n\).

Suppose now that \(7/10\le\theta<1\) and the last assertion of
(ii) fails. Take \(\alpha=\theta\), \(X=\alpha X_0<\theta\)
and choose \(\max(1,8\alpha/7)<c<8/7\) before selecting the
intervals in \eqref{localinputs}. Use the family \(\mathcal B_\eta\)
of Section~\ref{cert} with \(M=3500\), \(K=60\), and dilate by
\(\mathbf u\mapsto\alpha\mathbf u\). In the original coordinates
the weight remains \(1+x\), where \(x=\sum_j u_j\), so in the
dilated coordinates \(\mathbf z=\alpha\mathbf u\) it is
\(1+\alpha^{-1}\sum_j z_j\).
Use dilates of the approximating boxes from Section~\ref{test}.
The new lower cutoff is \(\alpha\eta\).
For each nonempty box the first upper endpoint is \(<4\alpha/7<c/2\). For this
factor the prime-sum argument applies with some \(p_0>2\)
satisfying \(p_0v_1<c\). At each later step the upper endpoints
satisfy either
\(\sum_{i\le j}v_i+v_j<\alpha\) or both
\(2\sum_{i<j}v_i<\alpha\) and \(3v_j<\alpha\), by \eqref{rules}
before dilation. All lengths needed in \eqref{mvt} are then \(<Y^\alpha=H\). Thus the same induction gives
the required moment, also after subdivision. Approximation and then
continuity at fixed \(\eta\) as \(\phi\uparrow\lambda\) show
that the dilated diagonal has nonnegative imaginary part at \(\lambda\).

\paragraph{Comparison of the phases.}
Dilation preserves \(\dd\omega\). On returning to the original
variables the coefficient of a marked coordinate in \eqref{marked}
is still \(u_j\), since the weight of the subvector is
\(1+x-u_j\). Only the phase changes, from
\(\pi p(1+2y)\) to \(\pi\lambda(1+2\theta y)\), both at \(y=x\)
and at \(y=x-u_j\). These phases agree at \(y=1/2\).
We shall vary their slope while keeping that value fixed.

Let \(I(\mathbf u)\) be the insertion set for \(\mathcal B_\eta\)
in the original coordinates. Define
\begin{align*}
 B_\eta(\mathbf u)&=1+x+\int_{I(\mathbf u)}(1+x+v)\dd v,\\
 J_\eta(k)&=\frac1{C_\eta}\int_{\mathcal B_\eta} B_\eta(\mathbf u)
        \sin\bigl(\pi+B+k(x-1/2)\bigr)\dd\omega,\qquad
        B=\pi(2p-1).
\end{align*}
By \eqref{insert} the normalized imaginary parts for the dilated
and original weights are \(J_\eta(k_0)\) and \(J_\eta(k_1)\), where
\[
 k_0=2\pi\lambda\theta,\qquad k_1=2\pi p,\qquad
 1.4<k_0/2\le k_1/2<1.704,\quad 0.263<B<0.265 .
\]
Indeed \(k_0/2\ge6069\pi/13600\) and \(B=67\pi/800\).
The normalization here is \(C_\eta\) in both cases. We have
\(J_\eta(k_0)\ge0\) and \(\limsup_{\eta\downarrow0}J_\eta(k_1)<0\)
by \eqref{linmargin}.

For \(k_0\le k\le k_1\), differentiation replaces the sine by
\[
 (1/2-x)\cos\bigl(B+k(x-1/2)\bigr).
\]
This is nonnegative on \(0\le x\le1/2\). Every vector in that
range off the bin boundaries belongs to \(\mathcal B_\eta\).
Indeed the first entry, if present, satisfies \(2\lceil Mu_1\rceil\le M\), since
\(M\) is even. Every later coordinate is at most \(1/4\).
There are fewer than \(M/K\le K\) tested coordinates, so at any
later tested step, writing \(j\) for the current bin index,
we have \((y+j)/M\le 1/2+1/4+(K+1)/M<1\).

For these vectors we can insert any coordinate, apart from
coincidences and bin endpoints, in the interval
in the interval
\[
 \eta<v<\frac{1-x}{2}-\frac{K+2}{2M}.
\]
Indeed \(x+v\le3/4<X_0\), and the earlier tests are unchanged.
From the insertion onwards every coordinate is at most \(v\).
At each tested step the rounded sum plus the current index,
divided by \(M\), is at most \(x+2v+(K+1)/M<1\). Hence
\[
 B_\eta(\mathbf u)\ge 1+x+\frac{1-x}{2}-\frac{K+2}{2M}-\eta
 \ge1.49-\eta\qquad (x\le1/2).
\]
On \(x>1/2\) retain only the negative part of the derivative
and extend its integral to all vectors, using
\[
 B_\eta(\mathbf u)\le1+X_0+\tfrac12(X_0^2-x^2)<2.5 .
\]
Since \(B+k(X_0-1/2)<3\pi/2\), the only negative contribution is
where \(0<k(x-1/2)<\pi/2-B\). Applying Section~\ref{loss} and
putting \(v=k|x-1/2|\) now gives
\begin{align*}
 \liminf_{\eta\downarrow0} k^2J_\eta'(k)
 &\ge 1.49\int_0^{1.4}v\cos(B-v)\dd v
          -2.5\int_0^{\pi/2-B}v\cos(B+v)\dd v\\
 &=1.49\bigl(1.4\sin(1.4-B)+\cos(1.4-B)-\cos B\bigr)\\
 &\qquad -2.5\bigl(\pi/2-B-\cos B\bigr)>0.1283 .
\end{align*}
The last inequality follows from \(\pi<3.14160\),
\(\sin(1.4-B)>0.90\), \(\cos(1.4-B)>0.41\) and \(\cos B>0.96\).
The alternating series through degrees seven and six give the
stated sine and cosine bounds. Finally
\(|J_\eta'(k)|\le 2.5\e^{X_0}\) by the mass bound in
Section~\ref{loss}. Fatou's lemma on \([k_0,k_1]\) yields
\[
 \liminf_{\eta\downarrow0}\bigl(J_\eta(k_1)-J_\eta(k_0)\bigr)
 \ge \int_{k_0}^{k_1}\liminf_{\eta\downarrow0}J_\eta'(k)\dd k\ge0 ,
\]
contrary to the two signs above. This completes the proof of
Theorem~\ref{extensions}.\hfill\(\square\)

\clearpage
\appendix
\section{A comparison by bounding insertions}\label{appinsert}
A comparison with Section~\ref{cert} is possible using the entire
family \(\cA_{\eta,X}\). We bound the insertion integral in
\eqref{insert} to obtain \(D(0.542875)>0\) with a different weight.
We first evaluate the test with the following parameters.
\[
 \phi=\frac{543}{1000},\qquad X=\frac{99}{100},\qquad
 \tau=\frac34,\qquad d=\frac47,\qquad
 \sigma(x)=\sin\bigl(a(1+2x)\bigr),\quad a=\pi\phi .
\]
We evaluate the sign test of Proposition~\ref{sign} with
\(b(\mathbf u)=1+\tau x\) on \(\cA=\cA_{\eta,X}\), including
\(b(\varnothing)=1\), and with \(b=0\) elsewhere.

\subsection{An identity for the insertion integral}
Take \(\mathcal F=\cA\) in \eqref{insert}.
The same change of variables with the sine replaced by one yields
\[
 \int_{\cA}\int_{I(\mathbf u)}(1+\tau(x+v))\dd v\,\dd\omega
        =\int_{\cA}x(1+\tau x)\dd\omega .
\]
It follows that for any real \(\beta_0\) we can write
\begin{align*}
 \im E_b(\pi)=\int_{\cA}\bigg[ &(1+\tau x)(\sigma(x)-\beta_0\tau x)\\
 &+\tau(\sigma(x)+\beta_0)\int_{I(\mathbf u)}(1+\tau(x+v))\dd v
 \bigg]\dd\omega .
\end{align*}
We take \(\beta_0=7/10\). The coefficient of the inner integral
then stays positive throughout \(0\le x\le d\), where we shall
remove a family of forbidden insertions.

\subsection{Upper and lower bounds for the insertion interval}
Up to a finite set of coincidences,
\[
 (\eta,u_-)\subseteq I(\mathbf u)\subseteq(\eta,u_+),\qquad
 u_-=\min\{(1-x)/2,X-x\},\quad u_+=\min\{d,X-x\}.
\]
An interval with upper endpoint at most \(\eta\) is empty. The upper
inclusion follows from the bound on the largest coordinate and the
total sum. For the lower inclusion, the tests before the inserted
position are unchanged. At and after this position the coordinate
is at most \(v\), and the partial sum is at most \(x+v\).
Thus \(x+2v<1\) ensures the first test in \eqref{rules}.

Write \(h_\pm=x+u_\pm\) and set
\begin{align*}
 \mathcal K_h(x)&=(1+\tau x)(\sigma(x)-\beta_0\tau x)
   +\tau(\sigma(x)+\beta_0)\bigl(h-x+\tfrac{\tau}{2}(h^2-x^2)\bigr),\\
 \mathcal K(x)&=\max\{\mathcal K_{h_+}(x),\mathcal K_{h_-}(x)\}.
\end{align*}
According to the sign of \(\sigma+\beta_0\), we use the upper
or lower inclusion. Replacing the lower endpoint \(\eta\) by
zero costs \(O(\eta)\) pointwise, even for an empty interval.
The normalized integral of this error is \(O(\eta)\) by
\(M_\eta([0,X])/C_\eta\le\e^X\). For later use write
\[
 \mathcal K_h=W_h\sigma+V_h,\quad
 W_h=1+\tau h+\tfrac{\tau^2}{2}(h^2-x^2),\quad
 V_h=\beta_0\tau\bigl(h-2x+\tfrac{\tau}{2}(h^2-3x^2)\bigr).
\]
On \([d,X]\) one has \(1<\phi(1+2x)<2\), \(W_h\ge1\), and
\(V_h/(\beta_0\tau)\le X-2d+\tau(X^2-3d^2)/2<0\). Thus both
branches are negative there. Define
\[
 I_0=\int_0^X\mathcal K(x)\dd x,\quad
 G_0(s)=-\int_s^X\mathcal K(x)\dd x\quad(d\le s<X),\quad
 G_0(s)=0\quad(s\ge X).
\]
In particular \(G_0\) is nonnegative and nonincreasing.

\subsection{Forbidden pairs}\label{pairs}
When \(x<d\), every vector passes \eqref{rules}. The first entry
passes by its size, and a failure at \(j\ge2\) would imply
\(x\ge S_j\ge j/(j+1)>d\). Also \(\sigma\) decreases on \([0,d]\),
and \(\sigma(d)>-1/2\) since \(1<\phi(1+2d)<7/6\).
Thus the upper estimate here uses \(u_+=V(x):=\min(d,X-x)\).

Consider a coordinate \(u>\max(x/2,3/14)\) of such a vector.
There is at most one. Define
\[
 f(u)=
 \begin{cases}
 \max\{1/2,1-2u\}, &3/14\le u<1/3,\\
 1/3,              &1/3\le u<1/2,\\
 (1-u)/2,          &1/2\le u<d .
 \end{cases}
\]
No \(v\) with \(f(u)<v<V(x)\) can be inserted. Indeed, put
\(a_1=\max(u,v)\) and \(a_2=\min(u,v)\). On the first range,
\(v>1/2\) and \(v+2u>1\). On the second both entries are
at least \(1/3\). On the last, \(u\ge1/2\) and \(u+2v>1\)
when \(v<u\), while \(v\ge u\) gives \(v+2u>1\).
In all cases \(a_1+2a_2\ge1\), and either \(a_1\ge1/2\) or
\(a_2\ge1/3\). The pair therefore fails at the second step.
Closure under deletion excludes every vector containing it.

For a real \(y\) let \([y]_+=\max(y,0)\). Put
\begin{equation}\label{gain}
 \Delta=\tau\int_{3/14}^d(\sigma(x)+\beta_0)
   \int_{\max(x/2,3/14)}^x
   \left[\int_{f(u)}^{V(x)}(1+\tau(x+v))\dd v\right]_+
     \frac{\dd u}{u}\dd x .
\end{equation}
We claim that
\begin{equation}\label{kernelbound}
 \frac{\im E_b(\pi)}{C_\eta}\le
 \frac1{C_\eta}\int_{\cA}\mathcal K(x)\dd\omega-\Delta+o(1)
 \qquad(\eta\downarrow0).
\end{equation}
To see this, remove the forbidden interval from the upper estimate
for each vector with the indicated coordinate. Its lower endpoint
is at least \(3/14\), hence exceeds \(\eta\) for small \(\eta\).
Delete \(u\). The remaining sum \(y=x-u<u\) makes every remaining
entry smaller than \(u\). Conversely, any ordered tail of this sum
can be used, since \(u+y<d\). The uniqueness of \(u\) precludes
overcounting. The exact subtraction before passage to the limit is
\[
 \tau\int_{3/14}^d\int_{[0,\min(u,d-u))}
 (\sigma(u+y)+\beta_0)
 \left[\int_{f(u)}^{V(u+y)}(1+\tau(u+y+v))\dd v\right]_+
 \frac{\dd M_\eta(y)}{C_\eta}\frac{\dd u}{u}.
\]
For fixed \(u\), Section~\ref{loss} gives the limit with \(\dd y\)
in place of \(\dd M_\eta(y)/C_\eta\). The endpoints have zero
limiting mass. The inner integral is uniformly bounded, and
\(u\ge3/14\), so dominated convergence applies. Substituting
\(x=u+y\) and reversing the order gives \eqref{gain}. This proves
\eqref{kernelbound}. The subtraction uses only \(x<d\), disjoint
from the range in which rejected prefixes contribute a loss.

\subsection{Rounding the prefix}
Use \(M=8400\), \(K=M/100\) and \(Q_0=10^{17}\). The covering
argument below also applies to the meshes \(M=6300\) and \(16800\)
with \(K=M/100\). Thus \(X=1-K/M\).
Only coordinates \(u>K/M\) can cause a rejection when \(x<X\).
For these coordinates take \(k=\lceil Mu\rceil\), in decreasing order
with ties, and write \(y\) for the running sum of bin indices,
including the current one. Accept the current step if
\begin{equation}\label{rounded}
 y+k\le M\quad\text{or}\quad
 (y=k,\ 7k\le4M)\quad\text{or}\quad
 (2(y-k)\le M,\ 3k\le M).
\end{equation}
Except on bin boundaries, every accepted step satisfies \eqref{rules}.
Thus any genuinely excluded vector is covered by its first rounded
rejection, which can occur earlier than the true rejection.
At this rejection, if the prefix contains \(r\) entries, then
\(rk\le y\) and its true sum exceeds
\[
 \frac{y-r}{M}\ \ge\ \frac{\ell}{M},\qquad
 \ell=y-\lfloor y/k\rfloor.
\]
For \(r=1\), rejection forces \(k>4M/7\), so \(\ell=k-1\ge 4M/7\).
For \(r\ge2\), \(y\ge2k\) and \(y+k>M\) give \(y>2M/3\). Since
\(k\ge64\),
\[
 \frac{\ell}{M}\ge\frac{y}{M}\left(1-\frac1k\right)
 >\frac23\left(1-\frac1{64}\right)>\frac47 .
\]
Thus every first rounded rejection occurs in the region where
\(\mathcal K<0\), even when the original test would still accept the vector.

Partition the excluded vectors by their first rounded rejection.
Enlarge each class to all ordered prefixes with that first rounded
failure, and then lift the restriction that subsequent coordinates
be smaller than the last prefix entry. These enlargements can only
increase the loss. As in Section~\ref{loss}, normalized integration
over the remaining coordinates gives \(G_0(s)\) in the limit for a
prefix of actual sum \(s\). We may bound this by \(G_0(\ell/M)\)
since \(G_0\) is nonincreasing. In particular, we charge nothing when
\(\ell\ge MX\). All prefix entries exceed \(K/M\), so the same
domination argument applies.

\subsection{Rational bounds for the three integrals}\label{rational}
We give the details of the calculation in
\texttt{Small\_Gaps\_Forward.py}. Write \(x_i=i/M\),
\(R=MX\), \(D=Md\) and \(\pi_0=3.14159265359\). In Machin's formula
\(\pi=16\arctan(1/5)-4\arctan(1/239)\) the partial sums with
12 and 13 terms give \(0<\pi_0-\pi<10^{-11}\).
Put
\[
 z_i=\pi_0\bigl(\phi(1+2x_i)-3/2\bigr),\qquad
 s_i=-\sum_{j=0}^{12}\frac{(-1)^j z_i^{2j}}{(2j)!}.
\]
Since \(|z_i|<3.01\), Taylor's theorem through degree 25 gives
\[
 |s_i-\sigma(x_i)|\le 10^{-11}+3.01^{26}/26!<10^{-10}.
\]

\paragraph{The full integral and the tails.}
The breakpoints \(X-d\) and \(2X-1\) of \(h_+\) and \(h_-\)
are mesh points. On each open cell the two functions are affine
and the formulas for \(W_h,V_h\) give
\[
 |W_h|<2.1,\qquad |W'_h|\le1.32,\qquad
 |W''_h|\le9/16,\qquad |V''_h|\le27/16.
\]
Since \(2\pi\phi<3.43\),
\[
 |\mathcal K_h''|\le 2.1(3.43)^2+2(1.32)(3.43)+9/16+27/16<40 .
\]
For \(\nu\in\{+,-\}\), denote by \(a_{i,\nu}\) the value of
\(\mathcal K_{h_\nu}(x_i)\) computed with \(s_i\) in place of
\(\sigma(x_i)\) and truncated towards zero to a multiple of
\(Q_0^{-1}\). Put
\begin{align*}
 e_M&=3\cdot10^{-10}+40/(12M^2),\\
 U_i&=\tfrac12\bigl(\max_\nu a_{i,\nu}+\max_\nu a_{i+1,\nu}\bigr)+e_M,\\
 L_i&=\tfrac12\max_\nu(a_{i,\nu}+a_{i+1,\nu})-e_M .
\end{align*}
Then
\[
 L_i\le M\int_{x_i}^{x_{i+1}}\mathcal K(x)\dd x\le U_i.
\]
Indeed, linear interpolation of either branch at distance \(t\)
from the left endpoint has error at most \(20t(1/M-t)\), apart
from the endpoint errors. Its mean is bounded by \(40/(12M^2)\).
For the upper bound, interpolating the two endpoint maxima dominates
both interpolants. For the lower bound one may integrate either
branch and take the larger result. In particular we do not need a
second derivative of the maximum where the two branches cross. Thus
\[
 I_0\le \widehat I:=\frac1M\sum_{i=0}^{R-1}U_i,\qquad
 G_0(x_\ell)\le\frac{g_\ell}{Q_0},\qquad
 g_\ell=\left\lceil-\frac{Q_0}{M}\sum_{i=\ell}^{R-1}L_i\right\rceil
 \quad(D\le\ell<R).
\]
Set \(g_\ell=0\) for \(\ell\ge R\).

\paragraph{The subtraction.}
We need a lower bound for \(\Delta\). Retain the cells
\((x_i,x_{i+1})\times(x_j,x_{j+1})\) in the variables \(x,u\)
for which
\[
 3M/14\le j<i<D,\qquad 2j\ge i+1 .
\]
They satisfy \(x/2<u<x\). The function \(f\) is nonincreasing,
as is \(V\), so that on such a cell the interval
\((f(x_j),V(x_{i+1}))\) is contained in the forbidden range.
Use the left endpoint for \(x\) in the linear factor, the right
endpoint for \(\sigma\), and
\(\int_{x_j}^{x_{j+1}}\dd u/u\ge1/(j+1)\).
With \(\lfloor y\rfloor_Q=\lfloor Q_0 y\rfloor/Q_0\), set
\begin{align*}
 T_i&=\sum_j \left\lfloor\frac1{j+1}\right\rfloor_Q
 \left[\int_{f(x_j)}^{V(x_{i+1})}(1+\tau(x_i+v))\dd v\right]_+,\\
 b_i^*&=\beta_0+\lfloor s_{i+1}-10^{-10}\rfloor_Q-Q_0^{-1},\qquad
 \widehat\Delta=\frac{\tau}{M}\sum_{3M/14\le i<D}\lfloor b_i^*T_i\rfloor_Q .
\end{align*}
Here \(j\) runs over the retained cells in row \(i\).
All \(b_i^*\) are positive, and \(\widehat\Delta\le\Delta\).
For fixed \(i\), the nonempty intervals form a final segment of
the \(j\)-range. The integral is quadratic in \(f(x_j)\) there,
so three cumulative sums suffice to evaluate \(T_i\) exactly.

\subsection{The forward recurrence}
For \(D_k=2k-1\), the bin mass has the upper bound
\[
 \log\frac{k}{k-1}=2\operatorname{arctanh}(1/D_k)
 \le\frac{2D_k}{D_k^2-1}\le\frac{w_k}{Q_0},\qquad
 w_k=\left\lceil Q_0\frac{2D_k}{D_k^2-1}\right\rceil .
\]

Set \(V_0=Q_0\), \(V_1=\cdots=V_M=0\) and \(A=0\), where \(A\)
accumulates the loss. Process \(k=M,M-1,\ldots,K+1\). For each \(k\) traverse
\(s=M,M-1,\ldots,0\) with \(V_s>0\). Set \(b_0=V_s\) and successively
for \(j=1,2,\ldots\) form
\[
 y=s+jk,\qquad b_j=\left\lceil\frac{b_{j-1}w_k}{jQ_0}\right\rceil .
\]
If \eqref{rounded} holds, add \(b_j\) to \(V_y\) and continue with
\(j+1\). The three alternatives in \eqref{rounded} give, respectively,
\(y\le M-k\), \(y=k\le 4M/7\) and \(y\le M/2+k\le 5M/6\).
Thus every update lies within the array, and the inner loop terminates
since \(y\) increases by \(k\) at each step. At the first failure,
add \(b_jg_\ell\) to \(A\) and stop without accessing \(V_y\).
Traversing \(s\) in decreasing order prevents reuse of new entries
in the same bin.

For the induction, suppose \(V_s/Q_0\) bounds the total mass of
accepted prefixes using only bins larger than \(k\), with index sum
\(s\). For \(j\) entries of the current bin the integration factor is
\[
 \int_{(k-1)/M<u_j<\cdots<u_1\le k/M}
       \prod_{i=1}^j\frac{\dd u_i}{u_i}
   =\frac{1}{j!}\left(\log\frac{k}{k-1}\right)^j .
\]
Indeed, the tests depend only on the bin indices. This identity
still holds when entry \(j\) is the first failure. Only the ordering
between the prefix and the remaining tail is dropped, so the \(j\)
entries within the prefix remain ordered. The recurrence gives
\[
 \frac{b_j}{Q_0}\ \ge\ \frac{V_s}{Q_0}
       \frac{1}{j!}\left(\frac{w_k}{Q_0}\right)^j .
\]
An accepted extension contributes to the next array of prefix masses,
including the case of zero entries by leaving \(V_s\) in place.
A rejected extension contributes at most \(b_jg_\ell/Q_0^2\) to the
limiting loss and has no successors. This proves inductively that
\(A/Q_0^2\) bounds the total loss from all first rounded failures.

For clarity, the implementation groups rejected masses by \(\ell\)
before multiplying by \(g_\ell\). A positive initial sum \(s\) is
strictly larger than \(k\), so \(y=k\) or \(y\ge2k\). On this set
\eqref{rounded} is equivalent to
\[
 y\le\max\bigl\{M-k,\ k\one_{7k\le4M},\
               (M/2+k)\one_{3k\le M}\bigr\}.
\]
If \(s+k\ge M+100\), the first extension fails and
\(\ell\ge M+100-\lfloor(M+100)/(K+1)\rfloor\ge R\).
These states make no contribution. This shortcut is used only
for the forward meshes \(M=8400,16800\).

We obtain the following upper bounds. All operations use integers
or rational numbers. Each displayed value is rounded towards
\(+\infty\) after the indicated quantity has been computed.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Contribution & Upper bound\\
\midrule
Unrestricted integral \(\widehat I\) & \(-0.379254225934\)\\
Loss from first rejections \(A/Q_0^2\) & \(0.391103474045\)\\
Forbidden pairs \(-\widehat\Delta\) & \(-0.012708031159\)\\
\midrule
Total before separate rounding & \(-0.000858783050\)\\
\bottomrule
\end{tabular}
\end{center}
The unrestricted integral tends to \(I_0\) after normalization,
by Section~\ref{loss}. Removing excluded vectors increases it by
at most the limiting loss bounded above. Together with
\eqref{kernelbound} this gives
\begin{equation}\label{insertmargin}
 \limsup_{\eta\downarrow0}\frac{\im E_b(\pi)}{C_\eta}
 \ \le\ \widehat I+\frac{A}{Q_0^2}-\widehat\Delta
 <-\frac{858}{10^6}.
\end{equation}
Appendix~\ref{back} checks the sign on a different mesh.

\subsection{Varying the window length}
Keep \(X,\tau\) and the support fixed. For a window of length \(v\)
times the mean let \(J_\eta(v)\) denote the right-hand side of
\eqref{insert} divided by \(C_\eta\). The coefficient of the sine
in this integral is independent of \(v\) and lies between zero and
\(1+\tau X+\tau^2X^2/2<2.02\). Put \(p=0.543\), \(q=0.542875\).
Integrate the derivative from \(p\) down to \(q\). For an upper
bound we keep only the part where \(\cos(\pi v(1+2x))<0\)
and enlarge the family to all vectors of total \(<X\).
The normalized mass is at most \(\e^X\), so Section~\ref{loss}
and dominated convergence apply. Substituting \(t=v(1+2x)\)
and extending the negative-cosine range gives
\begin{align*}
 \limsup_{\eta\downarrow0}\big(J_\eta(q)-J_\eta(p)\big)
 &\le 2.02\int_q^p\frac{\pi}{2v^2}
       \int_{1/2}^{3/2}t(-\cos\pi t)\dd t\dd v\\
 &= 2.02(1/q-1/p)<0.000857 .
\end{align*}
Together with \eqref{insertmargin} this proves that the limiting
upper bound is strictly negative at \(q\). The continuity argument in the proof of Theorem~\ref{main}
gives \(D(q)>0\) independently of the calculation on \(\mathcal B_\eta\).

\clearpage
\section{A second calculation for the insertion bound}\label{back}
We verify the sign at \(0.543\) in Appendix~\ref{appinsert} by
a different quadrature and recurrence. The program
\texttt{Small\_Gaps\_Backward.py} uses the same insertion bounds,
covering argument and forbidden pairs as the forward calculation.
Here \(M=6300\), \(K=63\) and \(Q=10^{18}\).

\subsection{Summation over a run of equal indices}
Let \(F_k(s)\) bound the future loss per unit mass after an accepted
prefix of index sum \(s\) in bins strictly larger than \(k\), with
bins \(k,k-1,\ldots,K+1\) still available. Start with \(F_K(s)=0\).
Write \(W_k\) for an upper bound on \(\log(k/(k-1))\) and \(H_\ell\)
for an upper bound on \(G_0(\ell/M)\), taking \(H_\ell=0\) for
\(\ell\ge MX\). These quantities are unscaled.

Let \(m\) be the largest number of consecutive entries in bin \(k\)
that pass \eqref{rounded} after a prefix of sum \(s\).
It is the largest applicable entry in the list
\[
 0,\qquad \left\lfloor\frac{M-s}{k}\right\rfloor-1,\qquad
 1\ \ (s=0,\ 7k\le4M),\qquad
 1+\left\lfloor\frac{M-2s}{2k}\right\rfloor\ \ (3k\le M).
\]
Indeed, for fixed \(s,k\), each test holds for an initial segment of
the positive integers \(j\) when \(y=s+jk\). At the first failure set
\(y=s+(m+1)k\), \(\ell=y-\lfloor y/k\rfloor\).
Separating the accepted runs from the first failure gives the recursion
\[
 F_k(s)=\sum_{j=0}^m\frac{W_k^j}{j!}F_{k-1}(s+jk)
                 +\frac{W_k^{m+1}}{(m+1)!}H_\ell .
\]
Here \(F_M(0)\) bounds the entire loss. Since the preceding bins
all have index greater than \(k\), either \(s=0\) or \(k<s\le M\).
We include this entire range, even when \(s+k>M\), since the
lower bound \(\ell/M\) on the actual prefix sum can still be
less than \(X\). For \(k=K+1,\ldots,M\), evaluate the sum
backwards, starting at \(R_{m+1}=H_\ell\) and setting
\[
 R_j=F_{k-1}(s+jk)+\frac{W_kR_{j+1}}{j+1},\quad
       j=m,m-1,\ldots,0,\qquad F_k(s)=R_0.
\]
The program rounds \(W_k,H_\ell\) and each \(R_j\) upwards to a
multiple of \(Q^{-1}\). All terms are nonnegative. The values
of \(s\) are processed in increasing order, so each \(s+jk\)
with \(j>0\) still refers to the previous layer.

For \(D_k=2k-1\), retaining the first two terms of
\(2\operatorname{arctanh}(1/D_k)\) and bounding the tail geometrically
gives the upper bound
\[
 W_k=\frac2{D_k}+\frac{2}{3D_k^3}+
                  \frac{2}{5D_k^3(D_k^2-1)}
\]
before rounding.

\subsection{Midpoint estimates and a second lower sum}
Take \(\pi_1=3.1415926535897932\). Using 16 and 17 terms in the
arctangent series gives \(0<\pi-\pi_1<10^{-16}\) by Machin's formula.
The sine Taylor polynomial through degree 36 evaluated at
\(\pi_1\phi(1+2x)\) approximates \(\sigma(x)\) with error at most
\[
 2\cdot10^{-16}+5.1^{37}/37!<10^{-15}=:e_1.
\]
On each cell of length \(1/M\), let \(s\) be this approximation
at the midpoint. Compute the maximum of the two branches there
with \(s\) in place of \(\sigma\). Its error is at most \(3e_1\)
since \(W_h<2.1\). If
\[
 |s+\beta_0|>e_1+3.43/(2M),
\]
the sign of \(\sigma+\beta_0\) is constant on the cell. The same
branch realizes the maximum throughout it and the midpoint
estimate for the cell mean has additional error at most
\(40/(24M^2)\) by Section~\ref{rational}. In the remaining two
cells we use the Lipschitz bound
\[
 |\mathcal K_h'|\le1.32+2.1\cdot3.43+
          0.7\cdot0.75(2+3\cdot0.75)<12 .
\]
The maximum has the same Lipschitz constant, giving an additional
error of at most \(12/(4M)\) in its mean. Round the upper bounds
for the means of \(\mathcal K\) and \(-\mathcal K\) separately
upwards to multiples of \(Q^{-1}\), sum and divide by \(M\).
For each tail round upwards once more to obtain \(H_\ell\).

For \eqref{gain} take a separate mesh of size \(N=2100\), with
the same cell conditions as in Section~\ref{rational} after replacing
\(M\) by \(N\). Sum first over \(i\) at fixed \(j\).
For the mass of the \(u\)-cell use convexity of \(1/u\), giving
\[
 \int_{j/N}^{(j+1)/N}\frac{\dd u}{u}\ge\frac{2}{2j+1}.
\]
Round this last bound and the right-endpoint sine approximation
plus \(\beta_0-e_1\) downwards to multiples of \(Q^{-1}\).
Integrate the linear factor exactly in \(v\) at \(x=i/N\).
We obtain the following upper bounds, with rounding as in
Appendix~\ref{appinsert}.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Contribution & Upper bound\\
\midrule
Unrestricted integral & \(-0.379254082128\)\\
Loss from first rejections \(F_M(0)\) & \(0.391448654994\)\\
Forbidden pairs & \(-0.012650045816\)\\
\midrule
Total before separate rounding & \(-0.000455472951\)\\
\bottomrule
\end{tabular}
\end{center}
Thus the coarser mesh also gives a strictly negative sign.

\subsection{Comparison with simpler weights and bounds}
One may omit the subtraction \(\Delta\), take \(\tau=11/20\),
\(\beta_0=1/2\) and use the forward calculation with
\(\phi=0.5443\), \(X=99/100\), \(M=16800\) and \(Q_0=10^{17}\).
The derivative estimates and the negativity on \([d,X]\) still
hold. The upper bounds for the full integral and the loss are
\(-0.297376089898\) and \(0.297211670439\), respectively.
Adding the unrounded bounds and rounding upwards gives
\(-0.000164419460\). At \(\phi=0.543\) the first two entries
of the forward table in Appendix~\ref{appinsert} would instead give a
positive upper bound. This is where the forbidden pairs enter.

For the constant weight take \(\tau=0\), \(\phi=219/400\),
\(X=49/50\), \(M=4200\), \(K=84\). The kernel reduces to
\(\sigma\) and the lower bound \(\ell/M\ge4/7\) follows as before
with \(k\ge85\). The forward calculation uses \(Q_0=10^{18}\)
and integrates the polynomial for the negative cosine in
Section~\ref{rational} term by term, now through degree 14 with
\(3.1416\) in place of \(\pi_0\). The error in the integrand
is at most \(|3.1416-\pi|+3^{16}/16!<10^{-5}\).
For the backward calculation take \(Q=10^{20}\) and use the
primitive \(-\cos(p\phi(1+2x))/(2p\phi)\) at
\(p=3.14159265358979323846\). The 24- and 25-term arctangent
bounds give \(0<\pi-p<10^{-20}\). Truncation at degree 40 in
the cosine gives a total error per endpoint at most
\(6^{41}/41!+2\cdot10^{-20}<10^{-17}\), using the bound two
for the derivative in \(p\). For this mesh \(s+k>M\) implies
\(\ell\ge4201-\lfloor4201/85\rfloor>MX\), so the backward
calculation may skip those states. The forward and backward
upper bounds are \(-0.000310688243351\) and
\(-0.000324286166655\), respectively.

\clearpage
\section{Reproducing the calculations}\label{reproduce}
The seven programs use only the standard library of Python 3.9 or
later. To reproduce the numerical estimates in Section~\ref{cert}, run
\begin{verbatim}
python -I -OO Small_Gaps_Signed.py
python -I -OO Small_Gaps_Direct.py
\end{verbatim}
The first program computes the forward and reverse bounds in
Sections~\ref{signedrec} and~\ref{signedreverse}. The second uses
the integrated marks of Section~\ref{directmark}. Both evaluate
the signs at \(867/1600\) and \(271/500\) and check the comparisons
in Section~\ref{windowcheck}. Each program also checks its
four entries against direct enumeration on a grid with \(M=42\),
\(K=6\). There are 503 first failures with \(y\le M\).

The second program checks the two kernels in \eqref{eq:kernels}
by comparing coefficients through degree 14 in each variable
with integrals computed from the moments of the two measures.
Replacing \(z,w\) by \(z/\sqrt2,w/\sqrt2\) and normalizing each
measure to mass one makes all 450 comparisons rational.

For the comparisons in Appendices~\ref{appinsert} and~\ref{back},
run the following commands.
\begin{verbatim}
python -I -OO Small_Gaps_Forward.py --full
python -I -OO Small_Gaps_Backward.py
python -I -OO Small_Gaps_Certificate.py
python -I -OO Small_Gaps_Audit.py
\end{verbatim}
The first two programs check the sign at \(0.543\). Omitting
\verb|--full| skips only the comparison at \(0.5443\).
The next two programs check the constant weight. The fourth also
checks the \(9/16\) calculation and the combinatorics on a smaller
grid with \(M=42\), \(K=6\), \(W_k=1/k\) and \(H_\ell=\max(36-\ell,0)\).
Direct enumeration of all 565 first failures, including those with
\(y>M\), gives the same rational sum as the unrounded backward
recurrence.

Finally, run
\begin{verbatim}
python -I -OO Small_Gaps_T23_Audit.py
\end{verbatim}

This program checks the Vandermonde averages and trace identities
on small grids, the subset calculation in Section~\ref{match},
the coefficients in \eqref{poly}, and the parameter inequalities
in Proposition~\ref{strip}. It also checks the examples in
Section~\ref{secmain}, the boundary polynomial construction in
Proposition~\ref{prop:degree} for even degrees through 16 and
the numerical inequalities used in Section~\ref{dilation}.
These finite checks are supplementary to the proofs.

\clearpage
\phantomsection

\end{document}